\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Operators without invariant subspaces in C*-algebras},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\fM}{\mathfrak{M}}
\newcommand{\sY}{\mathsf{Y}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Cyl}{Cyl}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\RE}{Re}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Operators without invariant subspaces in $C^*$-algebras]{Operators without invariant subspaces\\ in $C^*$-algebras}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 47A15; Secondary 46L05, 47C15, 22D12, 22D25, 47A46}
\keywords{invariant subspace, $C^*$-algebra of type I, irreducible representation, quasinilpotent operator, lattice of invariant subspaces, semiprojective $C^*$-algebra, simple $C^*$-algebra, virtually abelian group, group of type I, nonunitary representation, Schur's lemma, Bishop operator}

\begin{document}

\begin{abstract}
Let $A$ be a separable $C^*$-algebra of operators that acts irreducibly on an infinite-dimensional Hilbert space and is not of type~I. We prove that $A$ contains a quasinilpotent operator without nontrivial closed invariant subspaces. More generally, every compact metrizable space with a closed partial order in which any two elements have a supremum and an infimum, and with at least two elements, is isomorphic, with its order and its topology, to the lattice of closed invariant subspaces, with the strong operator topology, of a quasinilpotent operator in $A$. It follows that the algebra of compact operators is the only infinite-dimensional separable simple $C^*$-algebra with an irreducible representation in which every element has a nontrivial closed invariant subspace. For a second countable locally compact group that is not of type~I we associate with every operator $T$ on a Hilbert space a representation of the group by invertible operators on a Hilbert space whose closed invariant subspaces and intertwining operators correspond to those of $T$. Hence the group has an irreducible representation on a Hilbert space for which Schur's lemma fails. A countable discrete group has no such representation if and only if it is virtually abelian and all its elements have finite order.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $H$ be a complex Hilbert space. A closed subspace of $H$ is \emph{nontrivial} if it is different from $0$ and from $H$. The first bounded operators without nontrivial closed invariant subspaces were constructed on Banach spaces, by Enflo \cite{Enf87} and Read \cite{Rea84}; Read \cite{Rea97} also found quasinilpotent ones. Recently an operator without nontrivial closed invariant subspaces was constructed on $\ell^2$ \cite{A5}. We ask which $C^*$-algebras of operators contain operators without nontrivial closed invariant subspaces. In Section~\ref{sec:groups} we use such operators to show that Schur's lemma fails for some irreducible nonunitary representation of every second countable locally compact group that is not of type~I.

Let $\cK(H)$ be the algebra of compact operators on $H$. By a theorem of Aronszajn and Smith \cite{AS54}, every compact operator on a space of dimension at least two has a nontrivial closed invariant subspace. On the other hand, the operator in \cite{A5} is a norm limit of operators $B\otimes1$ with finite matrices $B$, and it belongs to a UHF algebra that acts irreducibly on $\ell^2$. These two algebras are typical for two classes of $C^*$-algebras. A separable $C^*$-algebra $A$ is \emph{of type}~I if $\pi(A)\supseteq\cK(H_\pi)$ for every irreducible representation $\pi$ of $A$ on a Hilbert space $H_\pi$. By Glimm's theorem \cite{Gli61}, see \cite[Section~9.1]{Dix77}, this is equivalent to the other definitions of this class. Commutative $C^*$-algebras, the algebra $\cK(H)$ and the Toeplitz algebra are of type~I. The infinite-dimensional UHF algebras, the irrational rotation algebras, the Cuntz algebras and the $C^*$-algebras of the countable discrete groups that are not virtually abelian, that is, have no abelian subgroup of finite index, are not of type~I.

\begin{mainthm}\label{thm:A}
Let $H$ be an infinite-dimensional Hilbert space, and let $A\subseteq\cB(H)$ be a separable $C^*$-algebra that acts irreducibly on $H$. If $A$ is not of type~\textup{I}, then $A$ contains a quasinilpotent operator without nontrivial closed invariant subspaces.
\end{mainthm}

If an irreducible algebra $A$ contains no compact operator except $0$, then it is not of type~I, and the theorem applies. It also applies to the algebras that contain $\cK(H)$ and whose quotient by $\cK(H)$ is not of type~I. The assumption on $A$ cannot be omitted, as the algebra $\cK(H)$ shows. In the Toeplitz algebra, whose quotient by the compact operators is commutative, every quasinilpotent element is compact and therefore has a nontrivial closed invariant subspace. We do not know which algebras of type~I contain operators without nontrivial closed invariant subspaces; see Section~\ref{sec:quest}.

For an operator $T$ on $H$ let $\Lat T$ be the lattice of its closed invariant subspaces. We identify a closed subspace with the orthogonal projection onto it, and $\Lat T$ carries the strong operator topology. A \emph{compact ordered lattice} is a compact metrizable space with a closed partial order in which any two elements have a supremum and an infimum. The lattice operations need not be continuous. For separable $H$ every compact lattice $\Lat T$ is of this kind. Conversely, every compact ordered lattice with at least two elements is, with its order and its topology, the lattice $\Lat T$ of an operator $T$ on $\ell^2$; see \cite[Theorem~1.1 and Corollary~1.2]{Tom26c}. Examples are the finite lattices, the interval $[0,1]$ and, for every separable $C^*$-algebra $B\ne0$, the lattice of its ideals $J$ with the weakest topology for which the functions $J\mapsto\|b+J\|$, $b\in B$, are continuous. This is a compact ordered lattice: a pointwise limit of such functions is a $C^*$-seminorm and hence a function of the same form, so the topology is compact; it is metrizable, because $B$ is separable; and the order is closed, because $J\subseteq J'$ if and only if $\|b+J'\|\le\|b+J\|$ for all $b\in B$. All these lattices occur in all algebras of Theorem~\ref{thm:A}.

\begin{mainthm}\label{thm:B}
Let $A$ and $H$ be as in Theorem~\textup{\ref{thm:A}}, and suppose that $A$ is not of type~\textup{I}. Let $X$ be a compact ordered lattice with at least two elements. Then there are a quasinilpotent operator $T\in A$ and a bijection $z\mapsto H_z$ of $X$ onto $\Lat T$ that is an isomorphism of ordered sets and a homeomorphism. Moreover, $\dim(H_b\ominus H_a)=\infty$ whenever $a<b$ in $X$.
\end{mainthm}

For $X=\{0,1\}$ this is Theorem~\ref{thm:A}. We state and prove Theorem~\ref{thm:A} separately, because its proof is shorter and does not depend on \cite{Tom26c}. If there is a bijection of $X$ onto $\Lat T$ that is an isomorphism of ordered sets and a homeomorphism, we say that $X$ is isomorphic to $\Lat T$.

\subsection*{Consequences}
The first corollary is a reformulation for abstract $C^*$-algebras and for single operators. For an operator $S$ let $C^*(S)$ be the $C^*$-algebra generated by $S$. An operator is irreducible if it commutes with no orthogonal projections except $0$ and $1$.

\begin{maincor}\label{cor:C}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $A$ be a separable $C^*$-algebra that is not of type~\textup{I}. Then $A$ has an irreducible representation $\pi$ on an infinite-dimensional space such that every compact ordered lattice with at least two elements is isomorphic to $\Lat\pi(a)$ for some $a\in A$. In particular, some operator in $\pi(A)$ has no nontrivial closed invariant subspace.
\item Let $S$ be an irreducible operator on $\ell^2$. If every operator in $C^*(S)$ has a nontrivial closed invariant subspace, then $C^*(S)$ is of type~\textup{I}.
\end{enumerate}
\end{maincor}

For simple algebras there is a dichotomy: among the infinite-dimensional separable simple $C^*$-algebras only the algebra of compact operators has the property in the theorem of Aronszajn and Smith.

\begin{maincor}\label{cor:D}
Let $A$ be an infinite-dimensional separable simple $C^*$-algebra and $\pi$ an irreducible representation of $A$. If $A$ is isomorphic to $\cK(\ell^2)$, then $\Lat\pi(a)$ is infinite for every $a\in A$. If $A$ is not isomorphic to $\cK(\ell^2)$, then every compact ordered lattice with at least two elements, in particular every such finite lattice, is isomorphic to $\Lat\pi(a)$ for some $a\in A$.
\end{maincor}

\begin{maincor}\label{cor:E}
For a countable discrete group $\Gamma$ the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Gamma$ has an abelian subgroup of finite index.
\item For every irreducible unitary representation $\pi$ of $\Gamma$ of dimension at least two, every operator in the norm closed algebra generated by $\pi(\Gamma)$ has a nontrivial closed invariant subspace.
\end{enumerate}
\end{maincor}

The next corollary concerns the operators that Bishop proposed in the 1950s as candidates for operators without nontrivial closed invariant subspaces. For irrational $\alpha$ let $(B_\alpha f)(x)=x\,f(\{x+\alpha\})$ on $L^2[0,1)$, where $\{\cdot\}$ is the fractional part. Davie \cite{Davie74} proved that $B_\alpha$ has nontrivial \emph{hyperinvariant} subspaces for almost all $\alpha$, that is, closed subspaces that are invariant under all operators that commute with $B_\alpha$, and Gallardo-Guti\'errez and Monsalve L\'opez \cite{GM26} and Tcaciuc \cite{Tca26} proved this recently for all $\alpha$. However, the $C^*$-algebra generated by $B_\alpha$ contains operators without nontrivial closed invariant subspaces.

\begin{maincor}\label{cor:F}
Let $\alpha$ be irrational. The $C^*$-algebra generated by the Bishop operator $B_\alpha$ contains a quasinilpotent operator without nontrivial closed invariant subspaces.
\end{maincor}

In Corollary~\ref{cor:D} the element $a$ depends on the representation $\pi$. The following remark shows that, already for $X=\{0,1\}$, this cannot be avoided if $A$ has a unit.

\begin{remark}\label{rem:rep}
Let $A$ be a unital $C^*$-algebra without one-dimensional representations, and let $a\in A$. Then there is an irreducible representation $\pi$ of $A$ such that $\pi(a)$ has an eigenvector and hence a nontrivial closed invariant subspace. Indeed, let $\lambda$ be a boundary point of the spectrum of $a$. Then $a-\lambda$ is a limit of invertible elements, but it is not invertible. So there are $x_k\in A$ with $\|x_k\|=1$ and $(a-\lambda)x_k\to0$. Hence $(a-\lambda)^*(a-\lambda)$ is not invertible, and there is a pure state of $A$ that vanishes on it. If $\pi$ is the GNS representation of this state and $\xi$ its cyclic vector, then $\pi(a)\xi=\lambda\xi$. For certain simple algebras the existence of a representation in which a given element has a nontrivial closed invariant subspace was studied in \cite{Lin92,Zha97,Zha02}.
\end{remark}

\subsection*{Nonunitary representations of groups}
Let $G$ be a locally compact group. By a \emph{representation} of $G$ on a Hilbert space $H$ we mean a homomorphism $\pi$ of $G$ into the group of invertible operators on $H$ such that $g\mapsto\pi(g)\xi$ is continuous for every $\xi\in H$. It need not be unitary. It is \emph{irreducible} if $H\ne0$ and no nontrivial closed subspace of $H$ is invariant under all operators $\pi(g)$. We say that \emph{Schur's lemma holds for} $G$ if, for every irreducible representation $\pi$ of $G$ on a Hilbert space, only the multiples of~$1$ commute with all operators $\pi(g)$. For irreducible unitary representations and for irreducible representations of finite dimension this is always true.

In general it is a question about invariant subspaces. If $S$ commutes with an irreducible representation, then $S$ has no nontrivial hyperinvariant subspace. Conversely, let $S$ be an operator on $\ell^2$ that has no nontrivial hyperinvariant subspace and is not a multiple of~$1$; such an operator was constructed recently in \cite{OAI26}. The unit ball of the commutant of $S$ contains a strongly dense sequence $(x_k)$. The free group with generators $g_1,g_2,\dots$ has the representation $g_k\mapsto2+x_k$, which is irreducible and commutes with $S$, and therefore Schur's lemma does not hold for this group. It does not hold for $\Z$ either: if $T$ is an operator on $\ell^2$ without nontrivial closed invariant subspaces and $c>\|T\|$, then the representation $n\mapsto(c+T)^n$ is irreducible and commutes with $T$. On Banach spaces this argument has been available since the work of Enflo and Read.

A second countable locally compact group $G$ is \emph{of type}~I if its full $C^*$-algebra $C^*(G)$ is of type~I; by Glimm's theorem this is the usual notion, see \cite[Chapter~13]{Dix77}. By a theorem of Thoma \cite{Tho64}, a countable discrete group is of type~I if and only if it has an abelian subgroup of finite index. If $G$ is not of type~I, then there is an irreducible unitary representation $\rho$ of $G$ such that $\rho(C^*(G))$ contains no compact operator except~$0$. Voiculescu's theorem applies to it, as in the proof of Theorem~\ref{thm:A}, and this leads to the following result.

\begin{mainthm}\label{thm:G}
Let $G$ be a second countable locally compact group that is not of type~\textup{I}. There are a separable infinite-dimensional Hilbert space $L$ and, for every operator $T$ on a Hilbert space $E$, a representation $\pi_T$ of $G$ on $L\otimes E$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The closed subspaces of $L\otimes E$ that are invariant under $\pi_T$ are the spaces $L\otimes E_0$ with $E_0\in\Lat T$.
\item Let $T'$ be an operator on a Hilbert space $E'$. An operator $S:L\otimes E\to L\otimes E'$ satisfies $S\pi_T(g)=\pi_{T'}(g)S$ for all $g\in G$ if and only if $S=1\otimes S_0$ for an operator $S_0:E\to E'$ with $S_0T=T'S_0$.
\end{enumerate}
If $T^*=-T$, then $\pi_T$ is unitary.
\end{mainthm}

By~(b), the representations $\pi_T$ and $\pi_{T'}$ are equivalent, that is, there is an invertible operator $S$ as in~(b), if and only if $T$ and $T'$ are similar. The map $E_0\mapsto L\otimes E_0$ in~(a) is an isomorphism of ordered sets and a homeomorphism for the strong operator topology. Together with Theorem~\ref{thm:B} this shows that every compact ordered lattice with at least two elements is isomorphic to the lattice of closed invariant subspaces of a representation of $G$. If $T$ is an operator on $\ell^2$ without nontrivial closed invariant subspaces, then $\pi_T$ is irreducible, and it commutes with $1\otimes T$, which is not a multiple of~$1$. This gives the first part of the following corollary.

\begin{maincor}\label{cor:H}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $G$ be a second countable locally compact group. If Schur's lemma holds for $G$, then $G$ is of type~\textup{I}.
\item For a countable discrete group $\Gamma$ the following statements are equivalent: \textup{(i)}~Schur's lemma holds for $\Gamma$; \textup{(ii)}~every irreducible representation of $\Gamma$ on a Hilbert space is finite-dimensional; \textup{(iii)}~$\Gamma$ has an abelian subgroup of finite index, and all elements of $\Gamma$ have finite order.
\end{enumerate}
\end{maincor}

The converse of~(a) is not true: the group $\Z$ is of type~I, because its irreducible unitary representations are one-dimensional, but Schur's lemma does not hold for $\Z$. If $G$ is amenable, then every uniformly bounded representation of $G$ on a Hilbert space is equivalent to a unitary one, by a theorem of Day \cite{Day50} and Dixmier \cite{Dix50}. Hence for amenable groups the irreducible representations for which Schur's lemma fails are not uniformly bounded.

\subsection*{Relation to earlier work}
The construction in this paper is based on the one in \cite{A5}, where the operator is a limit of operators $B\otimes1$ with finite matrices $B$. Badea \cite{Bad26} showed that such operators can be found near every infinite amplification of a nilpotent matrix. Chan \cite{Chan26} constructed a quasinilpotent generator $a$ of the CAR algebra and embeddings of this algebra into the hyperfinite factors $M$ of the types II$_\infty$ and III for which no projection in $M$ except $0$ and $1$ is invariant under $a$. For the hyperfinite factor of type II$_1$ operators without nontrivial invariant projections were found in \cite{OAI26p}, and Chan \cite{Chan26b} proved that every factor $M$ of type II or III with separable predual contains a nonzero quasinilpotent operator for which $0$ and $1$ are the only invariant projections in $M$. For a simple separable algebra all irreducible representations are equivalent up to automorphisms of the algebra, by a theorem of Kishimoto, Ozawa and Sakai \cite{KOS03}. So for UHF algebras of suitable type, Theorem~\ref{thm:A} follows from \cite{A5} and \cite{KOS03}. The same is true if $A$ contains such a UHF algebra that acts irreducibly on $H$. For other separable $C^*$-algebras we are not aware of earlier results of this kind. The proof of Theorem~\ref{thm:B} modifies the construction in \cite{Tom26c}, which uses ideas of Liu and Guo \cite{LG26} and of Yuan and Ren \cite{YR26}; the credits are given there in detail. The manuscripts \cite{A5,LG26,Tom26c,YR26}, on which the construction is based, have not been refereed. The proofs of Theorems~\ref{thm:A} and~\ref{thm:G} and of Corollary~\ref{cor:H} do not depend on them; in the proof of Theorem~\ref{thm:B} we use \cite{Tom26c}. For lifting and approximation of quasinilpotent elements in $C^*$-algebras see also \cite{LG26q}.

Harish-Chandra \cite{HC53} studied irreducible representations of semisimple Lie groups on Banach spaces under the assumption that the center of the enveloping algebra acts by multiples of the identity; this replaces Schur's lemma. In the theory of nonunitary representations one often considers representations $\pi$ for which the operators $\pi(f)$, where $f$ is continuous with compact support, are strongly dense in the algebra of all operators, see \cite{Fel65,God52}. For these Schur's lemma holds. Soergel \cite{Soe88} used an operator without nontrivial closed invariant subspaces on a Banach space to construct an irreducible representation of $SL(2,\R)$ on a Banach space in which an irreducible representation of a maximal compact subgroup has infinite multiplicity. Astengo, Cowling and Di Blasio \cite{ACD24} proved that the irreducible representations of $SL(2,\R)$ on Hilbert spaces have finite multiplicities if every operator on a Hilbert space of dimension at least two has a nontrivial closed invariant subspace. Soergel's construction replaces a complex parameter in a known family of representations by an operator. Theorem~\ref{thm:G} has the same form: for $E=\C$ it gives pairwise inequivalent irreducible representations $\pi_z$, $z\in\C$, which are unitary for $z\in i\R$, and in $\pi_T$ the number $z$ is replaced by the operator $T$. But for a group that is not of type~I such a family has to be constructed first. Theorem~\ref{thm:G} and Corollary~\ref{cor:H} are new, as far as we know.

\subsection*{The idea of the proofs}
In \cite{A5} the operator is a limit of matrices $T_n$ on spaces $K_n$ of finite dimension. The space $K_{n+1}$ consists of many copies of $K_n$, and $T_{n+1}$ is a small perturbation of $T_n\otimes1$. The perturbation is chosen such that polynomials in $T_{n+1}$ can act on the first and on the last copy of $K_n$ like two given polynomials in $T_n$, while they are small on the other copies and their norms are at most~$1$. These polynomials have large coefficients.

A $C^*$-algebra that is not of type~I need not contain any matrix algebra, and it may contain no projections except $0$ and $1$. By a theorem of Pimsner and Voiculescu \cite{PV82} this is the case for the reduced $C^*$-algebras of the nonabelian free groups. If $A$ contains no compact operators except $0$, then an element of $A$ cannot be changed on a finite-dimensional subspace of $H$ alone. There is always a transition between the old and the new behaviour, and the polynomials have to be bounded there as well. The transition from $T_n\otimes1$ to $T_{n+1}$ takes place along the segment between these two matrices, and the main observation is that the polynomials mentioned above are bounded by $1$ on the whole segment; see Proposition~\ref{prop:step}. For this we use that a power of the operators on the segment depends linearly on the parameter. Moreover, all these polynomials are divisible by a high power of the variable, and therefore they vanish on everything that belongs to earlier stages of the construction. So the matrices can be replaced by paths of matrices. The $C^*$-algebras that consist of such paths are one-dimensional noncommutative CW complexes. They are semiprojective by a theorem of Eilers, Loring and Pedersen \cite{ELP98}, and this makes it possible to find them in $A$; see Section~\ref{sec:lemmas}. The copies of the spaces come from Voiculescu's theorem \cite{Voi76}, which requires that $A$ contains no compact operators except $0$. The space $H$ is given in advance; its vectors are added in the course of the construction, as additional summands on which the polynomials vanish.

If $A$ contains the compact operators, we apply this construction to an irreducible representation of $A/\cK(H)$ whose image contains no compact operators except $0$; it exists, because $A/\cK(H)$ is not of type~I. We choose the operator such that the $C^*$-algebra generated by it and $1$ can be lifted to $A+\C1$. Then Voiculescu's theorem shows that it is unitarily equivalent to an operator on $H$ that differs from an element of $A$ by a compact operator. This operator belongs to $A$, because $\cK(H)\subseteq A$.

For Theorem~\ref{thm:G} we start with an irreducible unitary representation $\rho$ of $G$ such that $\rho(C^*(G))$ contains no compact operator except~$0$. By Voiculescu's theorem it is approximately equivalent to each of its finite multiples. Therefore we can enlarge the space in every step by a factor $\C^{M_n}$ and change the representation only slightly. We conjugate the representations with $\exp(D_n\otimes T)$, where $D_n=D_{n-1}\otimes1+c_nb_n\otimes J_n$ is selfadjoint of finite rank, $b_n$ commutes approximately with the operators of the representation for all $g$ in a large compact subset of $G$, and $J_n$ has the eigenvalues $1,\dots,M_n$. The conjugated representations converge to $\pi_T$. A shift $s_n$ on $\C^{M_n}$ raises the eigenvalues of $J_n$ by~$1$, and the conjugation multiplies it by $e^{c_nT}$. We choose the numbers $c_n$ such that each of the numbers $2^{-k}$, $k\ge0$, occurs infinitely often. Since $s_n$ almost fixes a unit vector, the operators $1\otimes e^{2^{-k}T}$ are strong limits of operators $\pi_T(f)$, where $f$ is continuous with compact support. This is why every closed subspace that is invariant under $\pi_T$ is also invariant under $1\otimes T$.

\subsection*{Conventions}
Hilbert spaces are complex, operators are bounded and linear, and inner products are linear in the first variable. $\cB(H)$ is the algebra of all operators on $H$. Representations of $C^*$-algebras are $*$-homomorphisms into $\cB(H)$; they may be degenerate, but irreducible representations are different from $0$. An operator is \emph{quasinilpotent} if its spectrum is $\{0\}$. Ideals of $C^*$-algebras are closed and two-sided. The symbol $1$ also denotes identity operators. For an element $a$ of a unital $C^*$-algebra let $C^*(a,1)$ be the $C^*$-algebra generated by $a$ and $1$. If $E$ is a $C^*$-algebra, let $E^+$ be the algebra of all $e+c$ with $e\in E$ and $c\in\C$ with a new unit, also if $E$ has a unit. For a representation $\kappa$ of $E$ let $\kappa^+(e+c)=\kappa(e)+c$ be the unital extension to $E^+$.

\section{The matrix step}\label{sec:step}

This section extends the step in \cite[Section~3]{A5} in two ways. We add a further summand $M$, and we estimate the polynomials on the whole segment between the old and the new matrix.

\subsection{Blocks}
A \emph{block} $(K,t)$ is a Hilbert space $K$ of dimension $d$, $1\le d<\infty$, with an operator $t$ on $K$ such that $t^d=0$ and such that there is a \emph{cyclic} vector $e$, that is, $e,te,\dots,t^{d-1}e$ is a basis of $K$. Then $\ran t^k=\spn\{t^je:j\ge k\}$ has dimension $d-k$ for $0\le k\le d$, and
\begin{equation}\label{eq:cyc}
\{q(t)v:q\in\C[z]\}=\ran t^k\qquad\text{if }v\in\ran t^k\setminus\ran t^{k+1}.
\end{equation}
Indeed, $v=t^kp(t)e$ with $p(0)\ne0$, and $p(t)$ is invertible in $\C[t]$. Let
\[
I(t)=\{q(t):q\in z^2\C[z]\},\qquad I_1(t)=\{G\in I(t):\|G\|\le1\}.
\]
Every $G\in I(t)$ is of the form $p_G(t)t^2$ with exactly one polynomial $p_G=\sum_{i<d-2}c_iz^i$. Let $L(t)$ be the maximum of $1$ and of the numbers $\sum_i(i+1)|c_i|$ for $G$ in the compact set $I_1(t)$. For contractions $R,S$ we have $\|R^k-S^k\|\le k\|R-S\|$. Hence for contractions $R$, $S$ on a Hilbert space of any dimension, for $G\in I_1(t)$ and $L=L(t)$
\begin{equation}\label{eq:lip}
\|p_G(R)\|\le L,\quad\|p_G(R)-p_G(S)\|\le L\|R-S\|,\quad\|p_G(R)R^2-p_G(S)S^2\|\le2L\|R-S\|.
\end{equation}

For Hilbert spaces $K$ and $M$ and $D\ge3$ let $K^D\oplus M$ be the orthogonal sum of $D$ copies of $K$, the \emph{slots}, and of $M$. We write its elements as $v=(v_0,\dots,v_{D-1};v_M)$, and $[b]_j$ is the element with $b\in K$ in the slot $j$ and $0$ elsewhere. Let
\[
V^-v=\sqrt2\,v_0,\qquad V^+v=\sqrt2\,v_{D-1}.
\]
For $G_-,G_+\in\cB(K)$ let $\diag(G_-,G_+)$ be the operator $v\mapsto[G_-v_0]_0+[G_+v_{D-1}]_{D-1}$. It vanishes on the other slots and on $M$, and its norm is $\max\|G_\pm\|$. Sums over $\pm$ have two terms.

\subsection{The step}

\begin{lemma}\label{lem:mult}
For $d\ge1$ and $0<\tau<1$ there are $D\ge2d+1$ and complex numbers $u_0=-1$, $u_{D-1}=1$ and $u_j$ with $|u_j|\le\tau$ for $0<j<D-1$ such that $\prod_j(1-u_jz)\equiv1$ modulo $z^d$.
\end{lemma}

\begin{proof}
This is \cite[Lemma~3.1]{A5}; we give a short proof. Start with the product $(1+z)(1-z)$. Let $1\le k<d$, and suppose that a product $p$ of factors $1-uz$ satisfies $p\equiv1+az^k$ modulo $z^{k+1}$. Choose an integer $N>|a|\tau^{-k}$ and multiply $p$ by $(1-\frac aNz^k)^N$, which is $1-az^k$ modulo $z^{k+1}$. The new product is $1$ modulo $z^{k+1}$, and $1-\frac aNz^k$ is the product of $k$ factors $1-uz$ with $u^k=\frac aN$, so that $|u|<\tau$. The steps $k=1,\dots,d-1$ give a product that is $1$ modulo $z^d$. Finally we add factors with $u=0$ until there are at least $2d+1$ factors.
\end{proof}

\begin{proposition}\label{prop:step}
Let $(K,t)$ be a block of dimension $d$, $L=L(t)$ and $0<\tau<1$. There is a number $D\ge3$, which depends only on $d$ and $\tau$, such that the following holds. Let $M$ be a finite-dimensional Hilbert space, possibly $0$, and let $\omega\in\cB(M)$ with $\omega^d=0$ and $\|t\|,\|\omega\|\le1-\tau$. Let $K'=K^D\oplus M$ and $s_0=(t\otimes1)\oplus\omega$, where $t\otimes1$ acts as $t$ in every slot. There are $s_1\in\cB(K')$ and $\mu>0$ such that with
\[
s_\lambda=s_0+\lambda(s_1-s_0),\qquad0\le\lambda\le1,
\]
we have:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\|s_1-s_0\|\le\tau$, and hence $\|s_\lambda\|\le1$. Moreover, $(K',s_1)$ is a block, and $s_\lambda^{\dim K'}=0$ for all $\lambda$.
\item If $v,w\in K'$, $\|v\|,\|w\|\le2$ and $\|V^-v\|,\|V^+w\|\ge\frac12$, then $\RE\ip{Gv}w\ge\mu$ for some $G\in I_1(s_1)$.
\item For $G_-,G_+\in I_1(t)$ there is a polynomial $q\in z^2\C[z]\cap z^d\C[z]$ with
\[
\|q(s_\lambda)\|\le1\quad(0\le\lambda\le1)\qquad\text{and}\qquad\|q(s_1)-\diag(G_-,G_+)\|\le20L\tau.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The plan.} Let $x=t\otimes1$ on $K^D$. We construct an operator $y$ that commutes with $x$ and is close to $-t$ on the slot $0$, to $t$ on the slot $D-1$ and to $0$ on the other slots, and a small perturbation $S(\eps)$ of $x$ with $S(\eps)^d=\eps y$. The values of the polynomials $\frac12(\eps^{-2}z^{2d}\pm\eps^{-1}z^{d+1})$ at $S(\eps)$ are $\frac12(y^2\pm yS(\eps))$. For the sign $+$ this operator is close to $t^2$ on the slot $D-1$, for the sign $-$ on the slot $0$, and it is close to $0$ on all other slots. If we replace the factor $t^2$ in $G_\pm=p_{G_\pm}(t)t^2$ by these polynomials, we obtain~(c) for $\lambda=1$; this is the reason for the factor $z^2$ in the definition of $I(t)$. The summand $M$ is attached by a second, much smaller perturbation. We prove~(c) before~(b), because the size of this perturbation is fixed in the proof of~(c).

\emph{The operator $s_1$.} Let $D$ and $u_j$ be as in Lemma~\ref{lem:mult}; they depend only on $d$ and $\tau$. On $K^D$ let $(yv)_j=u_jtv_j+\tau v_{j-1}$, where $v_{-1}=0$. Then $xy=yx$. The operator $y-u_jx$ maps vectors with $v_0=\dots=v_{j-1}=0$ to vectors with $v_0=\dots=v_j=0$. So $\prod_j(y-u_jx)=0$. Expanding this product, the coefficient of $x^ky^{D-k}$ is the coefficient of $z^k$ in $\prod_j(1-u_jz)$, and $x^d=0$. Hence $y^D=0$.

Let $e$ be a cyclic vector for $t$, and let $g_{ij}=x^iy^j[e]_0$ for $0\le i<d$ and $0\le j\le D$; so $g_{iD}=0$. The component of $g_{ij}$ in the slot $j$ is $\tau^jt^ie$, and the components in the slots with larger numbers vanish. So the vectors $g_{ij}$ with $j<D$ form a basis of $K^D$. Let $R$ be the operator on $K^D$ with $Rg_{d-1,j}=g_{0,j+1}$ and $Rg_{ij}=0$ for $i<d-1$. For $\eps\in\R$ let $S(\eps)=x+\eps R$. Then $S(\eps)g_{ij}=g_{i+1,j}$ for $i<d-1$ and $S(\eps)g_{d-1,j}=\eps g_{0,j+1}$. Therefore $S(\eps)^dg_{ij}=\eps g_{i,j+1}$, that is,
\begin{equation}\label{eq:power}
S(\eps)^d=\eps y\qquad\text{for all }\eps\in\R .
\end{equation}
In particular, $S(\eps)$ commutes with $y$. We fix $\eps\in(0,1]$ with $\eps\|R\|\le\tau/2$.

If $M\ne0$, let $\{\omega^if_k:1\le k\le r,\ 0\le i<m_k\}$ be a Jordan basis of $M$, so $\omega^{m_k}f_k=0$ and $1\le m_k\le d$. Let $R'$ be the operator on $K'$ with $R'g_{d-1,D-1}=f_1$, $R'(\omega^{m_k-1}f_k)=f_{k+1}$ for $k<r$, and $R'=0$ on the other vectors of the basis $\{g_{ij}\}\cup\{\omega^if_k\}$. If $M=0$, let $R'=0$. For $\eps'\in(0,1]$ with $\eps'\|R'\|\le\tau/2$ let
\[
s_1=(S(\eps)\oplus\omega)+\eps'R'.
\]
Then
\begin{equation}\label{eq:segment}
s_\lambda=(S(\lambda\eps)\oplus\omega)+\lambda\eps'R'.
\end{equation}

(a) We have $\|s_1-s_0\|\le\eps\|R\|+\eps'\|R'\|\le\tau$ and $\|s_0\|\le1-\tau$. We arrange the basis of $K'$ in the order
\begin{equation}\label{eq:order}
g_{00},g_{10},\dots,g_{d-1,0},\ g_{01},\dots,g_{d-1,D-1},\ f_1,\omega f_1,\dots,\ f_2,\omega f_2,\dots
\end{equation}
By~\eqref{eq:segment} the operator $s_\lambda$ maps every vector in this list to a multiple of the next one, and the last one to $0$. For $\lambda=1$ these multiples are $1$, $\eps$ or $\eps'$. This proves~(a), and $[e]_0$ is a cyclic vector for $s_1$.

(c) Let $p_\pm=p_{G_\pm}$ and
\[
q_0(z)=\sum_\pm p_\pm(z)\cdot\tfrac12\bigl(\eps^{-2}z^{2d}\pm\eps^{-1}z^{d+1}\bigr).
\]
All exponents of $q_0$ are at least $d+1$. Let $S_\lambda=S(\lambda\eps)$; this is a contraction with $\|S_\lambda-x\|\le\tau$. By~\eqref{eq:power}
\[
W_{\pm,\lambda}:=\tfrac12\bigl(\eps^{-2}S_\lambda^{2d}\pm\eps^{-1}S_\lambda^{d+1}\bigr)=\tfrac12\bigl(\lambda^2y^2\pm\lambda yS_\lambda\bigr).
\]
Let $\sigma$ be the operator that is $-1$ on the slot $0$, $1$ on the slot $D-1$ and $0$ on the other slots, and let $Z=x\sigma=\sigma x$. Then
\[
(y-Z)v=(0,u_1tv_1,\dots,u_{D-2}tv_{D-2},0)+\tau(0,v_0,\dots,v_{D-2}),
\]
so $\|y-Z\|\le2\tau$, and $\|y\|\le\|t\|+\tau\le1$, $\|Z\|\le1$. Hence
\[
\|y^2-Z^2\|\le4\tau,\qquad\|yS_\lambda-Zx\|\le\|(y-Z)S_\lambda\|+\|Z(S_\lambda-x)\|\le3\tau .
\]
Since $Z^2=x^2\sigma^2$ and $Zx=x^2\sigma$, we get $\|W_{\pm,\lambda}-Z_{\pm,\lambda}\|\le\frac72\tau$ for $Z_{\pm,\lambda}=\frac12x^2(\lambda^2\sigma^2\pm\lambda\sigma)$, and $\|Z_{\pm,\lambda}\|\le\frac12(\lambda^2+\lambda)\le1$. Let $C_\lambda=\sum_\pm p_\pm(x)Z_{\pm,\lambda}$. Since $p_\pm(x)x^2=G_\pm\otimes1$, the operator $C_\lambda$ acts as
\[
\tfrac12(\lambda^2+\lambda)G_-+\tfrac12(\lambda^2-\lambda)G_+\ \text{ on the slot }0,\qquad\tfrac12(\lambda^2-\lambda)G_-+\tfrac12(\lambda^2+\lambda)G_+\ \text{ on the slot }D-1,
\]
and as $0$ on the other slots. Therefore
\begin{equation}\label{eq:Clambda}
\|C_\lambda\|\le\tfrac12(\lambda^2+\lambda)+\tfrac12(\lambda-\lambda^2)=\lambda\le1,\qquad C_1=\diag(G_-,G_+)\ \text{ on }K^D .
\end{equation}
By~\eqref{eq:lip} for the contractions $S_\lambda$ and $x$
\[
\|q_0(S_\lambda)-C_\lambda\|\le\sum_\pm\bigl(\|p_\pm(S_\lambda)\|\cdot\tfrac72\tau+\|p_\pm(S_\lambda)-p_\pm(x)\|\bigr)\le9L\tau .
\]
The coefficients of $q_0$ are bounded by a constant that depends only on $\eps$, $d$ and $L$. By~\eqref{eq:segment} $s_\lambda\to S_\lambda\oplus\omega$ uniformly in $\lambda$ as $\eps'\to0$, and $q_0(\omega)=0$ because $\omega^d=0$. So we can choose $\eps'$ such that in addition
\[
\|q_0(s_\lambda)-q_0(S_\lambda)\oplus0\|\le L\tau\qquad\text{for all }\lambda\in[0,1]\text{ and all }G_\pm\in I_1(t).
\]
With $\beta=10L\tau$ we obtain $\|q_0(s_\lambda)-C_\lambda\oplus0\|\le\beta$. Let $q=q_0/(1+\beta)$. By~\eqref{eq:Clambda} $\|q(s_\lambda)\|\le1$ for all $\lambda$, and $\|q(s_1)-C_1\oplus0\|\le\beta\|q(s_1)\|+\beta\le2\beta$.

(b) Now $s_1$ is fixed. Let $b_0,b_1,\dots$ be the basis~\eqref{eq:order}. So $\ran s_1^k=\spn\{b_l:l\ge k\}$. For $d^2\le l<dD$ the vector $b_l$ is one of the $g_{ij}$ with $j\ge d$. Since $(yv)_0=-tv_0$ and $t^d=0$, the component of $g_{ij}$ in the slot $0$ is $0$ for $j\ge d$. The $b_l$ with $l\ge dD$ lie in $M$. Hence all vectors in $\ran s_1^{d^2}$ have the component $0$ in the slot $0$. On the other hand $y[b]_{D-1}=[tb]_{D-1}$. So the slot $D-1$ is contained in the kernel of $y^d$ on $K^D$, which is $\spn\{g_{ij}:j\ge D-d\}\subseteq\ran s_1^{dD-d^2}$, and $dD-d^2\ge d^2+1$ because $D\ge2d+1$.

Let $v,w$ be as in~(b). Then $v_0\ne0$, so $v\in\ran s_1^k\setminus\ran s_1^{k+1}$ for some $k<d^2$. By~\eqref{eq:cyc} $\{Gv:G\in I(s_1)\}=\ran s_1^{k+2}\supseteq\ran s_1^{d^2+1}$, and this space contains the slot $D-1$. So there is $G_0\in I(s_1)$ with $G_0v=[w_{D-1}]_{D-1}$, and $\ip{G_0v}w=\|w_{D-1}\|^2>0$. Hence the maximum of $\RE\ip{Gv}w$ over $G\in I_1(s_1)$ is positive for every pair $(v,w)$ as in~(b). It is a continuous function of $(v,w)$, and the set of these pairs is compact and not empty. Let $\mu$ be the minimum.
\end{proof}

\section{Algebras of paths}\label{sec:paths}

For a $*$-homomorphism $\sigma:E\to\cB(F)$, where $E$ is a $C^*$-algebra and $F$ a finite-dimensional Hilbert space, let
\[
\Cyl(\sigma)=\{(e,f)\in E\oplus C([0,1],\cB(F)):f(0)=\sigma(e)\},\qquad\iota_\sigma:E\to\Cyl(\sigma),\ \iota_\sigma(e)=(e,\sigma(e)),
\]
where $\sigma(e)$ denotes the constant function. A \emph{one-dimensional noncommutative CW complex} is a $C^*$-algebra of the form
\[
E=\{(a,f)\in G\oplus C([0,1],F_1):f(0)=\varphi_0(a),\ f(1)=\varphi_1(a)\},
\]
where $G$ and $F_1$ are finite-dimensional $C^*$-algebras and $\varphi_0,\varphi_1:G\to F_1$ are $*$-homomorphisms. We allow $G=0$ and $F_1=0$, and $\varphi_0,\varphi_1$ need not be unital. Let $\cN$ be the class of all $C^*$-algebras that are isomorphic to such an algebra.

\begin{lemma}\label{lem:N}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $E\in\cN$ is separable and semiprojective: if $\cJ_1\subseteq\cJ_2\subseteq\cdots$ are ideals of a $C^*$-algebra $\fM$ and $\cJ$ is the closure of their union, then for every $*$-homomorphism $E\to\fM/\cJ$ there are $m$ and a $*$-homomorphism $E\to\fM/\cJ_m$ whose composition with the quotient map $\fM/\cJ_m\to\fM/\cJ$ is the given one.
\item All irreducible representations of $E\in\cN$ are finite-dimensional.
\item If $E\in\cN$ and $\sigma:E\to\cB(F)$ is a $*$-homomorphism with $\dim F<\infty$, then $\Cyl(\sigma)\in\cN$. The algebra $\{0\}$ belongs to $\cN$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is \cite[Theorem~6.2.2]{ELP98}; see also \cite{End16}, where the passage from $E$ to $\Cyl(\sigma)$, starting with $\{0\}$, is used to describe the semiprojective subhomogeneous $C^*$-algebras. If $\varphi_0$ or $\varphi_1$ is not unital, one can also apply this theorem to the unital complex $E^+$, which is given by the algebras $G\oplus\C$ and $F_1$ and the homomorphisms $(a,c)\mapsto\varphi_i(a)+c(1-\varphi_i(1))$. If $E^+$ is semiprojective, then so is $E$: a homomorphism $E\to\fM/\cJ$ extends to a unital homomorphism $E^+\to\fM^+/\cJ$, and a lift of it to $\fM^+/\cJ_m$ maps $E$ into $\fM/\cJ_m$, because the character of $\fM^+$ with the kernel $\fM$ vanishes on the image of $E$.

(b) The ideal $C_0((0,1),F_1)$ of $E$ has the quotient $G$. So every irreducible representation of $E$ is equivalent to $(a,f)\mapsto\rho(a)$ or to $(a,f)\mapsto\rho(f(s))$, where $0<s<1$ and $\rho$ is an irreducible representation of $G$ or of $F_1$.

(c) The homomorphism $\sigma$ is a direct sum of finitely many irreducible representations and of a zero representation. Choose $0=r_0<r_1<\dots<r_k=1$ such that all numbers $s$ that occur in these irreducible representations, as in the proof of~(b), are among the $r_i$. Cutting the interval at the points $r_i$ we see that $E$ is also given by the algebras $G'=G\oplus F_1^{k-1}$ and $F_1'=F_1^k$ and by homomorphisms $\varphi_0',\varphi_1'$, and $\sigma$ is the composition of the projection of $E$ to $G'$ and of a homomorphism $\sigma':G'\to\cB(F)$. Now $\Cyl(\sigma)$ is given by the algebras $G'\oplus\cB(F)$ and $F_1'\oplus\cB(F)$ and the homomorphisms $(a,b)\mapsto(\varphi_0'(a),\sigma'(a))$ and $(a,b)\mapsto(\varphi_1'(a),b)$.
\end{proof}

\section{Homomorphisms with prescribed restrictions}\label{sec:lemmas}

In Sections~\ref{sec:lemmas}--\ref{sec:end}, $A$ is a separable $C^*$-algebra and $\pi:A\to\cB(H)$ is an irreducible representation on a separable infinite-dimensional Hilbert space $H$ with
\begin{equation}\label{eq:nocompact}
\pi(A)\cap\cK(H)=0 .
\end{equation}
For a finite-dimensional subspace $F\subseteq H$ let $P_F$ be the orthogonal projection onto $F$, and let
\begin{gather*}
A_F=\{a\in A:\pi(a)P_F=P_F\pi(a)\},\qquad r_F:A_F\to\cB(F),\quad r_F(a)=\pi(a)|_F,\\
I_F=\{a\in A_F:r_F(a)=0\}.
\end{gather*}
So $A_F$ is a $C^*$-algebra and $I_F$ is an ideal of $A_F$; for $a\in I_F$ we have $\pi(a)P_F=0=P_F\pi(a)$. The next lemma is Kadison's transitivity theorem \cite{Kad57} in the form that we need.

\begin{lemma}\label{lem:kad}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $b\in\cB(H)$ there is $a\in A$ with $\pi(a)P_F=bP_F$, $P_F\pi(a)=P_Fb$ and $\|a\|\le2\|b\|$. In particular, $r_F$ is surjective.
\item If $a\in A$, $c\in\C$ and $\pi(a)+c$ is compact, then $\pi(a)+c=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Decomposing $b$ into its real and its imaginary part, it suffices to find for self-adjoint $b$ a self-adjoint $a\in A$ with $\pi(a)P_F=bP_F$ and $\|a\|\le\|b\|$. Let $F'=F+bF$ and let $c$ be the compression of $b$ to $F'$. So $c$ agrees with $b$ on $F$ and $\|c\|\le\|b\|$. By Kadison's theorem there is a self-adjoint $a_0\in A$ with $\pi(a_0)|_{F'}=c$. Let $h(s)=\max(-\|b\|,\min(s,\|b\|))$ and $a=h(a_0)$; since $h(0)=0$, $a\in A$. Then $\pi(a)|_{F'}=h(c)=c$.

(b) For $c=0$ this is~\eqref{eq:nocompact}. If $c\ne0$, let $a'=-a/c$. Then $1-\pi(a')$ is compact. For $b\in A$ the operator $\pi(b)-\pi(a'b)=(1-\pi(a'))\pi(b)$ belongs to $\pi(A)\cap\cK(H)=0$. Since the vectors $\pi(b)\xi$ with $b\in A$ and $\xi\in H$ span a dense subspace of $H$, we get $\pi(a')=1$.
\end{proof}

The following lemma makes use of the semiprojectivity. It allows us to replace approximate homomorphisms by homomorphisms without changing their restrictions to finite-dimensional subspaces.

\begin{lemma}\label{lem:exact}
Let $E\in\cN$. For $i\ge1$ let $F_i\subseteq H$ be a finite-dimensional subspace, $\sigma_i:E\to\cB(F_i)$ a $*$-homomorphism and $\Phi_i:E\to A_{F_i}$ a map with $r_{F_i}\circ\Phi_i=\sigma_i$. Suppose that $\sup_i\|\Phi_i(e)\|<\infty$ for $e\in E$ and that the norms of
\[
\Phi_i(e)+\Phi_i(e')-\Phi_i(e+e'),\quad\Phi_i(ce)-c\Phi_i(e),\quad\Phi_i(e)\Phi_i(e')-\Phi_i(ee'),\quad\Phi_i(e)^*-\Phi_i(e^*)
\]
tend to $0$ as $i\to\infty$, for all $e,e'\in E$ and $c\in\C$. Then for all sufficiently large $i$ there are $*$-homomorphisms $\psi_i:E\to A_{F_i}$ with $r_{F_i}\circ\psi_i=\sigma_i$ such that $\|\psi_i(e)-\Phi_i(e)\|\to0$ for every $e\in E$.
\end{lemma}

\begin{proof}
Let $\fM$ be the $C^*$-algebra of all bounded sequences $(a_i)$ with $a_i\in A_{F_i}$. For $m\ge1$ let $\cJ_m$ be the ideal of all $(a_i)$ with $a_i\in I_{F_i}$ for all $i$ and $a_i=0$ for $i>m$. The closure $\cJ$ of $\bigcup_m\cJ_m$ consists of all $(a_i)$ with $a_i\in I_{F_i}$ and $\|a_i\|\to0$. The map $e\mapsto(\Phi_i(e))_i+\cJ$ is a $*$-homomorphism from $E$ to $\fM/\cJ$: the four differences above tend to $0$, and $r_{F_i}$ maps them to $0$ because $\sigma_i$ is a $*$-homomorphism. By Lemma~\ref{lem:N}(a) it lifts to a $*$-homomorphism $E\to\fM/\cJ_m$ for some $m$. The components of this lift with the indices $i>m$ are $*$-homomorphisms $\psi_i:E\to A_{F_i}$, and the elements $\psi_i(e)-\Phi_i(e)$, $i>m$, belong to $I_{F_i}$ and tend to $0$.
\end{proof}

The next lemma provides copies of finite-dimensional representations and allows us to add new vectors.

\begin{lemma}\label{lem:copies}
Let $E\in\cN$, let $F\subseteq H$ be a finite-dimensional subspace, $\psi:E\to A_F$ a $*$-homomorphism and $\sigma=r_F\circ\psi$. Let $\kappa$ be a representation of $E$ on a finite-dimensional space $N$ such that
\begin{equation}\label{eq:contained}
\kappa(e)+c=0\qquad\text{for all }e\in E\text{ and }c\in\C\text{ with }\pi(\psi(e))+c=0 .
\end{equation}
Let $\cG\subset E$ and $Y\subset H$ be finite sets and $\delta>0$. Then there are finite-dimensional subspaces $F_\kappa$ and $M$ of $H$ such that $F$, $F_\kappa$ and $M$ are pairwise orthogonal, with the sum $F'$, a unitary $U:N\to F_\kappa$ and a $*$-homomorphism $\psi':E\to A_{F'}$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\|\psi'(g)-\psi(g)\|\le\delta$ for $g\in\cG$, and $\dist(y,F')\le\delta$ for $y\in Y$;
\item $\pi(\psi'(E))$ leaves $F$, $F_\kappa$ and $M$ invariant, $r_F\circ\psi'=\sigma$, and $\pi(\psi'(e))|_{F_\kappa}=U\kappa(e)U^*$ for $e\in E$.
\end{enumerate}
If $Y=\emptyset$, we can take $M=0$. Condition~\eqref{eq:contained} holds if $\kappa$ is unitarily equivalent to a direct sum of finitely many representations $e\mapsto\pi(\psi(e))|_{N_i}$, where the $N_i\ne0$ are finite-dimensional subspaces of $H$ that reduce $\pi(\psi(E))$.
\end{lemma}

\begin{proof}
The last statement is clear. Let $\psi_\perp$ be the representation $e\mapsto\pi(\psi(e))|_{H\ominus F}$ of $E$. If $\psi_\perp^+(e+c)$ is compact, then $\pi(\psi(e))+c$ is compact, because $\dim F<\infty$. By Lemma~\ref{lem:kad}(b) it is $0$, and $\kappa^+(e+c)=0$ by~\eqref{eq:contained}. So $\kappa^+$ vanishes on all elements of $E^+$ that $\psi_\perp^+$ maps to compact operators. By Voiculescu's theorem \cite{Voi76}, see \cite[Section~II.5]{Dav96}, $\psi_\perp^+$ is approximately unitarily equivalent to $\psi_\perp^+\oplus\kappa^+$. By another part of this theorem, $\psi_\perp^+$ is approximately unitarily equivalent to a direct sum of irreducible representations $\rho_l$, $l\ge1$, on spaces $G_l$. The irreducible representations of $E^+$ are those of $E$ and the character with the kernel $E$. So $\dim G_l<\infty$ by Lemma~\ref{lem:N}(b). Hence there are unitaries $W_k:H\ominus F\to N\oplus\bigoplus_lG_l$ with
\[
\Bigl\|W_k\psi_\perp(e)W_k^*-\Bigl(\kappa\oplus\bigoplus_l\rho_l\Bigr)(e)\Bigr\|\longrightarrow0\qquad(k\to\infty,\ e\in E).
\]
For every $k$ choose $l_k\ge0$ such that for all $y\in Y$ the vector $W_k(1-P_F)y$ has distance at most $1/k$ from $N_k=N\oplus G_1\oplus\dots\oplus G_{l_k}$, and $l_k=0$ if $Y=\emptyset$. Let $F_k'=F\oplus W_k^*N_k$, let $P_k$ be the projection onto $F_k'$, and
\[
\sigma_k'=\sigma\oplus W_k^*(\kappa\oplus\rho_1\oplus\dots\oplus\rho_{l_k})W_k:E\to\cB(F_k').
\]
Then $\|\pi(\psi(e))P_k-\sigma_k'(e)P_k\|\to0$ for all $e\in E$. Let
\[
b_k(e)=\sigma_k'(e)P_k-\pi(\psi(e))P_k-P_k\pi(\psi(e))(1-P_k).
\]
Then $b_k(e)P_k=\sigma_k'(e)P_k-\pi(\psi(e))P_k$ and $P_kb_k(e)=\sigma_k'(e)P_k-P_k\pi(\psi(e))$. The norm of $b_k(e)$ is at most $\|\sigma_k'(e)P_k-\pi(\psi(e))P_k\|+\|(1-P_k)\pi(\psi(e^*))P_k\|$, and this tends to $0$. By Lemma~\ref{lem:kad}(a) there are $a_k(e)\in A$ with
\[
\pi(a_k(e))P_k=b_k(e)P_k,\qquad P_k\pi(a_k(e))=P_kb_k(e),\qquad\|a_k(e)\|\le2\|b_k(e)\| .
\]
So $\Phi_k(e)=\psi(e)+a_k(e)$ belongs to $A_{F_k'}$, $r_{F_k'}(\Phi_k(e))=\sigma_k'(e)$ and $\|\Phi_k(e)-\psi(e)\|\to0$. By Lemma~\ref{lem:exact} there are $*$-homomorphisms $\psi_k:E\to A_{F_k'}$ for all large $k$ with $r_{F_k'}\circ\psi_k=\sigma_k'$ and $\|\psi_k(e)-\psi(e)\|\to0$ for $e\in E$. It suffices to take $\psi'=\psi_k$ with a large $k$, $F_\kappa=W_k^*N$ and $M=W_k^*(G_1\oplus\dots\oplus G_{l_k})$.
\end{proof}

The last lemma attaches a path to a homomorphism.

\begin{lemma}\label{lem:attach}
Let $E\in\cN$, let $F\subseteq H$ be a finite-dimensional subspace, $\psi:E\to A_F$ a $*$-homomorphism and $\sigma=r_F\circ\psi$. For every finite set $\cG\subset E$ and $\delta>0$ there is a $*$-homomorphism $\psi^\sharp:\Cyl(\sigma)\to A_F$ with
\[
r_F(\psi^\sharp(e,f))=f(1)\quad((e,f)\in\Cyl(\sigma))\qquad\text{and}\qquad\|\psi^\sharp(\iota_\sigma(g))-\psi(g)\|\le\delta\quad(g\in\cG).
\]
\end{lemma}

\begin{proof}
Let $(u_i)_{i\ge1}$ be an approximate unit of the ideal $I_F$ with $0\le u_i\le1$ that is quasicentral in $A_F$ \cite{Arv77}, that is, $au_i\to a$ for $a\in I_F$ and $au_i-u_ia\to0$ for $a\in A_F$. Let $\theta:\cB(F)\to A_F$ be a linear map with $r_F\circ\theta=1$ and $\theta(b^*)=\theta(b)^*$; it exists, because $r_F$ is surjective by Lemma~\ref{lem:kad}(a). For $\varphi\in C_0((0,1],\cB(F))$ write $\varphi=\sum_kb_k\otimes\varphi_k$ with a basis $(b_k)$ of $\cB(F)$, and let
\[
\Psi_i(\varphi)=\sum_k\theta(b_k)\varphi_k(1-u_i).
\]
Here $\varphi_k(1-u_i)$ is defined in $A^+$, and $\Psi_i(\varphi)\in A$. Since $\pi(u_i)P_F=0$, we have $\Psi_i(\varphi)\in A_F$ and $r_F(\Psi_i(\varphi))=\varphi(1)$. Let
\[
\Phi_i(e,f)=\psi(e)+\Psi_i(f-f(0))\qquad((e,f)\in\Cyl(\sigma)).
\]
Then $r_F(\Phi_i(e,f))=\sigma(e)+f(1)-f(0)=f(1)$.

We show that the maps $\Phi_i$ are asymptotically multiplicative. For $a\in I_F$ and $g\in C_0((0,1])$ we have $ag(1-u_i)\to0$; this is clear if $g$ is a polynomial without constant term, and the general case follows. For $a\in A_F$ and $g\in C([0,1])$ the commutators of $a$ and $g(1-u_i)$ tend to $0$. The elements
\[
\psi(e)\theta(b)-\theta(\sigma(e)b),\qquad\theta(b)\psi(e)-\theta(b\sigma(e)),\qquad\theta(b)\theta(b')-\theta(bb')
\]
belong to $I_F$. Therefore, for $e,e'\in E$ and $\varphi,\varphi'\in C_0((0,1],\cB(F))$, the elements
\[
\psi(e)\Psi_i(\varphi')-\Psi_i(\sigma(e)\varphi'),\quad\Psi_i(\varphi)\psi(e')-\Psi_i(\varphi\sigma(e')),\quad\Psi_i(\varphi)\Psi_i(\varphi')-\Psi_i(\varphi\varphi'),\quad\Psi_i(\varphi)^*-\Psi_i(\varphi^*)
\]
tend to $0$. For $(e,f),(e',f')\in\Cyl(\sigma)$, $\varphi=f-f(0)$ and $\varphi'=f'-f'(0)$ we have
\[
ff'-f(0)f'(0)=\sigma(e)\varphi'+\varphi\sigma(e')+\varphi\varphi',
\]
and so $\Phi_i(e,f)\Phi_i(e',f')-\Phi_i(ee',ff')\to0$. The maps $\Phi_i$ are linear and uniformly bounded, and $\Cyl(\sigma)\in\cN$ by Lemma~\ref{lem:N}(c). Lemma~\ref{lem:exact} for $F_i=F$ and $\sigma_i(e,f)=f(1)$ gives $*$-homomorphisms $\psi_i^\sharp$ with $r_F(\psi_i^\sharp(e,f))=f(1)$ and $\|\psi_i^\sharp(e,f)-\Phi_i(e,f)\|\to0$. Since $\Phi_i(\iota_\sigma(g))=\psi(g)$, we can take $\psi^\sharp=\psi_i^\sharp$ with a large $i$.
\end{proof}

\section{The construction}\label{sec:constr}

We keep the assumptions of Section~\ref{sec:lemmas}. Let $\tilde A$ be a unital $C^*$-algebra that contains $A$ as an ideal and is spanned by $A$ and $1$, and let $\tilde\pi$ be a unital representation of $\tilde A$ on $H$ that extends $\pi$. For instance, $\tilde A=A^+$ and $\tilde\pi=\pi^+$; if $A$ has a unit, we can also take $\tilde A=A$.

\begin{theorem}\label{thm:rep}
There is an element $t\in A$ such that $T=\pi(t)$ is a quasinilpotent contraction without nontrivial closed invariant subspaces and $\tilde\pi$ is isometric on the $C^*$-algebra $C^*(t,1)\subseteq\tilde A$.
\end{theorem}

If $A\subseteq\cB(H)$, $\pi$ is the inclusion and $\tilde A=A+\C1\subseteq\cB(H)$, then the last statement is clear. It is needed for the algebras that contain compact operators. A reader who is interested only in algebras without compact operators can ignore the sets $\Lambda_n$, the second sentence of~\ref{H3}, the summands $\ev_{k,\lambda}$ and $0$ of the representation $\kappa$, and the third part of the step below.

\subsection{The data}
Let $(\eta_j)_{j\ge1}$ be a dense sequence in $H$ with $\|\eta_1\|=1$. A $*$-polynomial is a polynomial in two noncommuting variables that stand for an element of a unital $C^*$-algebra and its adjoint; we write $p(a)$ for its value at $a$ and $p(0)$ for its constant term. Let $p_1,p_2,\dots$ be all $*$-polynomials with coefficients in $\Q+i\Q$.

\emph{Overview.} We shall construct nilpotent elements $x_n$ of algebras $E_n$ of paths and homomorphisms $\psi_n:E_n\to A$, and $t$ will be the limit of the elements $t_n=\psi_n(x_n)$. A finite-dimensional subspace $F_n$ of $H$ reduces $\pi(t_n)$, and $\pi(t_n)$ acts on it as the matrix $T_n$ of a block. The element $x_{n+1}$ consists of $x_n$ and of the segment $\Theta_{n+1}(\lambda)=s_\lambda$ from Proposition~\ref{prop:step}, which leads from $(T_n\otimes1)\oplus\omega_n$ to $T_{n+1}$. So every polynomial $q$ that is divisible by $z^{\dim F_n}$ satisfies $\|q(t_{n+1})\|\le\max_\lambda\|q(s_\lambda)\|$.

We construct finite-dimensional subspaces $F_0\subseteq F_1\subseteq\cdots$ of $H$ and algebras $E_n\in\cN$ of the form
\[
E_0=\{0\},\qquad E_n=\Cyl(\sigma_{n-1})\quad\text{with a representation }\sigma_{n-1}:E_{n-1}\to\cB(F_n)\quad(n\ge1).
\]
So the elements of $E_n$ are the families $(f_1,\dots,f_n)$ with $f_k\in C([0,1],\cB(F_k))$ and $f_k(0)=\sigma_{k-1}(f_1,\dots,f_{k-1})$. By Lemma~\ref{lem:N}(c) $E_n\in\cN$. For $1\le k\le n$ and $\lambda\in[0,1]$ let $\ev_{k,\lambda}(f_1,\dots,f_n)=f_k(\lambda)$, a representation of $E_n$ on $F_k$. We shall choose numbers $\tau_k>0$ and elements
\[
x_n=(\Theta_1,\dots,\Theta_n)\in E_n,\qquad\|\Theta_k(\lambda)-\Theta_k(\lambda')\|\le\tau_k|\lambda-\lambda'| .
\]
For every $*$-polynomial $p$, in the algebra $E_n^+$,
\begin{equation}\label{eq:normp}
\|p(x_n)\|=\max\Bigl(|p(0)|,\max_{1\le k\le n,\,0\le\lambda\le1}\|p(\Theta_k(\lambda))\|\Bigr).
\end{equation}

The data of \emph{stage} $n\ge0$ consist of three groups.
\begin{enumerate}[label=(H\arabic*)]
\item\label{H1} \emph{Matrices.} A finite-dimensional subspace $F_n\subseteq H$ with $\dist(\eta_j,F_n)\le2^{-n}$ for $1\le j\le n$ and an operator $T_n$ on $F_n$ such that $(F_n,T_n)$ is a block; let $d_n=\dim F_n$ and $L_n=L(T_n)$. The algebra $E_n$ and an element $x_n$ as above with $x_n^{d_n}=0$, $\|x_n\|\le\tau_1+\dots+\tau_n$ and, if $n\ge1$, $\Theta_n(1)=T_n$.
\item\label{H2} \emph{Numbers.} Numbers $\mu_n,\tau_n,\tau_{n+1},m_n>0$ and a finite set $\Lambda_n\subset[0,1]$ such that every point of $[0,1]$ has distance at most $m_n$ from $\Lambda_n$. They satisfy
\begin{gather}
\tau_{n+1}\le\min(\tau_n/2,2^{-n-2}),\qquad\gamma_{n+1}:=20L_n\tau_{n+1}\le2^{-n-3}\min(\mu_0,\dots,\mu_n),\label{eq:tau}\\
8\tau_{n+1}\sum_{k<d_n}(n+1)^{k+1}\le1,\label{eq:quasi}\\
\|p_j(a)-p_j(b)\|\le2^{-n}\text{ for }j\le n\text{ and contractions }a,b\text{ with }\|a-b\|\le4\tau_{n+1},\label{eq:pj}\\
m_n\le\tau_{n+1},\quad\|p_j(\Theta_k(\lambda))-p_j(\Theta_k(\lambda'))\|\le2^{-n}\text{ for }j,k\le n\text{ and }|\lambda-\lambda'|\le m_n.\label{eq:net}
\end{gather}
In~\eqref{eq:pj} $a$ and $b$ are elements of an arbitrary unital $C^*$-algebra.
\item\label{H3} \emph{Homomorphism.} A $*$-homomorphism $\psi_n:E_n\to A_{F_n}$ with $r_{F_n}\circ\psi_n=\ev_{n,1}$ if $n\ge1$. For all $k$ with $1\le k\le n$ and all $\lambda\in\Lambda_n$ there is a finite-dimensional subspace of $H$ that reduces $\pi(\psi_n(E_n))$ and on which $\pi\circ\psi_n$ is unitarily equivalent to $\ev_{k,\lambda}$, and there is a nonzero finite-dimensional subspace on which $\pi\circ\psi_n$ is~$0$.
\end{enumerate}
Let $t_n=\psi_n(x_n)\in A$. So $F_n$ reduces $\pi(t_n)$, and $\pi(t_n)|_{F_n}=T_n$.

The numbers in~\ref{H2} can be chosen when the matrices $T_n,\Theta_1,\dots,\Theta_n$ and the numbers $\mu_0,\dots,\mu_n$ are known; they do not depend on $\psi_n$. For $n=0$ let $F_0=\C\eta_1$, $T_0=0$, $d_0=1$, $x_0=0$, $\psi_0=0$, $\tau_0=\mu_0=1$ and $L_0=1$. Then~\ref{H1} and~\ref{H3} are clear, and we choose $\tau_1$, $m_0$ and $\Lambda_0$.

\subsection{The step from \texorpdfstring{$n$}{n} to \texorpdfstring{$n+1$}{n+1}}
Note that $\|x_n\|+\tau_{n+1}\le\sum_{m\ge1}2^{-m-1}=\frac12$. Let $D$ be the number in Proposition~\ref{prop:step} for $d_n$ and $\tau=\tau_{n+1}$, and let $\sigma=r_{F_n}\circ\psi_n$.

\emph{First part: the space $F_{n+1}$.} We apply Lemma~\ref{lem:copies} to $\psi_n$, $F_n$, $\cG=\{x_n\}$, $Y=\{\eta_1,\dots,\eta_{n+1}\}$ and the representation
\[
\kappa=\sigma^{(D-1)}\oplus\bigoplus_{k\le n,\ \lambda\in\Lambda_n}\ev_{k,\lambda}\oplus0,
\]
where $\sigma^{(D-1)}$ is the sum of $D-1$ copies of $\sigma$ and $0$ is the zero representation on $\C$. By~\ref{H3} condition~\eqref{eq:contained} holds. Let $F_{n+1}=F'$ and $\psi_n'=\psi'$ be the space and the homomorphism that the lemma gives for $\delta=\min(\tau_{n+1}/3,2^{-n-1})$. So
\begin{equation}\label{eq:small1}
\|\psi_n'(x_n)-t_n\|\le\tau_{n+1}/3,\qquad\dist(\eta_j,F_{n+1})\le2^{-n-1}\quad(j\le n+1).
\end{equation}
Let $\sigma_n=r_{F_{n+1}}\circ\psi_n'$. The space $F_{n+1}$ is the orthogonal sum of $D$ subspaces $U_jF_n$, $1\le j\le D$, with isometries $U_j:F_n\to F_{n+1}$, $U_1=1$, on which $\sigma_n$ acts as $U_j\sigma(\cdot)U_j^*$, and of a subspace $M_n$ that is invariant under $\sigma_n$. The subspace $M_n$ contains subspaces on which $\sigma_n$ is equivalent to $\ev_{k,\lambda}$, for $k\le n$ and $\lambda\in\Lambda_n$, and to the zero representation on $\C$. Let $\omega_n=\sigma_n(x_n)|_{M_n}$.

We identify $F_{n+1}$ with $F_n^D\oplus M_n$. Let $O$ be a unitary on $\C^D$ that maps $2^{-1/2}(c_0+c_{D-1})$ to $c_0$, where $c_0,\dots,c_{D-1}$ is the standard basis. On $F_n^D=F_n\otimes\C^D$ we use the unitary $b\otimes c\mapsto\sum_j\ip{Oc}{c_{j-1}}U_jb$ onto the sum of the spaces $U_jF_n$. It intertwines $\sigma\otimes1$ with the restriction of $\sigma_n$, and it maps $2^{-1/2}([b]_0+[b]_{D-1})$ to $U_1b=b$. Hence $F_n$ is embedded into $F_{n+1}=F_n^D\oplus M_n$ by
\begin{equation}\label{eq:embed}
b=2^{-1/2}\bigl([b]_0+[b]_{D-1}\bigr)\qquad(b\in F_n),
\end{equation}
and $\sigma_n(x_n)=(T_n\otimes1)\oplus\omega_n$. We have $\omega_n^{d_n}=0$ because $x_n^{d_n}=0$, and $\|T_n\|,\|\omega_n\|\le\|x_n\|\le1-\tau_{n+1}$.

\emph{Second part: the matrix $T_{n+1}$.} We apply Proposition~\ref{prop:step} to the block $(F_n,T_n)$, $\tau_{n+1}$, $M_n$ and $\omega_n$. We obtain the operators $s_\lambda$ on $F_{n+1}$ with $s_0=\sigma_n(x_n)$, and we put
\[
T_{n+1}=s_1,\quad \Theta_{n+1}(\lambda)=s_\lambda,\quad\mu_{n+1}=\mu,\quad E_{n+1}=\Cyl(\sigma_n),\quad x_{n+1}=(x_n,\Theta_{n+1})\in E_{n+1}.
\]
Then $\|x_{n+1}\|\le\|x_n\|+\tau_{n+1}$. Since $d_{n+1}>d_n$ and $s_\lambda^{d_{n+1}}=0$, we have $x_{n+1}^{d_{n+1}}=0$. So~\ref{H1} holds for $n+1$. Now we choose the numbers $\tau_{n+2}$, $m_{n+1}$ and the set $\Lambda_{n+1}$ of~\ref{H2}.

\emph{Third part: preparation for~\ref{H3}.} We apply Lemma~\ref{lem:copies} to $\psi_n'$, $F_{n+1}$, $\cG=\{x_n\}$, $Y=\emptyset$ and
\[
\kappa'=\bigoplus_{\lambda\in\Lambda_{n+1}}\sigma_n\ \oplus\bigoplus_{k\le n,\ \lambda''\in\Lambda_{n+1}}\ev_{k,\lambda'}\ \oplus\ 0,
\]
where $\lambda'=\lambda'(\lambda'')$ is a point of $\Lambda_n$ with $|\lambda'-\lambda''|\le m_n$. Condition~\eqref{eq:contained} holds, because $\sigma_n$, $\ev_{k,\lambda'}$ and $0$ are equivalent to restrictions of $\pi\circ\psi_n'$ to subspaces of $F_{n+1}$. We obtain a homomorphism $\psi_n'':E_n\to A_{F_{n+1}\oplus F_{\kappa'}}$ with $\|\psi_n''(x_n)-\psi_n'(x_n)\|\le\tau_{n+1}/3$. On $F_{n+1}\oplus F_{\kappa'}$ the representation $\pi\circ\psi_n''$ is equivalent to $\sigma^\sharp=\sigma_n\oplus\kappa'$, and it is $\sigma_n$ on $F_{n+1}$.

\emph{Fourth part: the homomorphism $\psi_{n+1}$.} Let $\psi^\sharp:\Cyl(\sigma^\sharp)\to A_{F_{n+1}\oplus F_{\kappa'}}$ be the homomorphism of Lemma~\ref{lem:attach} for $\psi_n''$ with $\|\psi^\sharp(\iota_{\sigma^\sharp}(x_n))-\psi_n''(x_n)\|\le\tau_{n+1}/3$. For $(e,f)\in E_{n+1}=\Cyl(\sigma_n)$ let $\chi(e,f)=(e,g)$, where $g(r)$, $0\le r\le1$, is the direct sum of
\begin{itemize}
\item $f(r)$ on $F_{n+1}$,
\item $f(r\lambda)$ on the summand $\sigma_n$ of $\kappa'$ with the index $\lambda\in\Lambda_{n+1}$,
\item $\ev_{k,\lambda'+r(\lambda''-\lambda')}(e)$ on the summand $\ev_{k,\lambda'}$ of $\kappa'$ with the index $(k,\lambda'')$,
\item $0$ on the last summand.
\end{itemize}
Then $g(0)=\sigma^\sharp(e)$, so $\chi$ is a $*$-homomorphism from $E_{n+1}$ to $\Cyl(\sigma^\sharp)$. Let $\psi_{n+1}=\psi^\sharp\circ\chi$. The restriction of $\pi(\psi^\sharp(e,g))$ to $F_{n+1}\oplus F_{\kappa'}$ is $g(1)$. So $r_{F_{n+1}}(\psi_{n+1}(e,f))=f(1)$, and on the summands of $F_{\kappa'}$ the representation $\pi\circ\psi_{n+1}$ is equivalent to $\ev_{n+1,\lambda}$ for $\lambda\in\Lambda_{n+1}$, to $\ev_{k,\lambda''}$ for $k\le n$ and $\lambda''\in\Lambda_{n+1}$, and to $0$. This proves~\ref{H3} for $n+1$. By~\eqref{eq:net} and since $\tau_k\le1$, the distance between $\chi(x_{n+1})$ and $\iota_{\sigma^\sharp}(x_n)$ is at most $\max(\tau_{n+1},m_n)=\tau_{n+1}$. Together with the three small errors we obtain
\begin{equation}\label{eq:tn}
\|t_{n+1}-t_n\|\le2\tau_{n+1}.
\end{equation}

\subsection{The limit}
By~\eqref{eq:tn} and~\eqref{eq:tau} the limit
\begin{equation}\label{eq:limit}
t=\lim_nt_n\in A\quad\text{exists, and}\quad\|t-t_n\|\le\sum_{m>n}2\tau_m\le4\tau_{n+1},\quad\|t\|\le\tfrac12 .
\end{equation}
Let $T=\pi(t)$. The union of the spaces $F_n$ is dense in $H$ by~\ref{H1}.

\begin{lemma}\label{lem:quasi}
The operator $T$ is quasinilpotent, and $\tilde\pi$ is isometric on $C^*(t,1)$.
\end{lemma}

\begin{proof}
We have $t_n^{d_n}=\psi_n(x_n^{d_n})=0$. So for $|\zeta|\ge1/(n+1)$ the norm of $(\zeta-t_n)^{-1}=\sum_{k<d_n}\zeta^{-k-1}t_n^k$ is at most $\sum_{k<d_n}(n+1)^{k+1}$, and $\zeta-t$ is invertible in $\tilde A$ by~\eqref{eq:quasi} and~\eqref{eq:limit}. Hence the spectrum of $t$ is $\{0\}$.

Let $j\le n$. The homomorphism $\psi_n$ has a unital extension $E_n^+\to\tilde A$. Therefore, by~\eqref{eq:pj} and~\eqref{eq:limit}, by~\eqref{eq:normp}, by~\eqref{eq:net}, by~\ref{H3} and again by~\eqref{eq:pj},
\begin{align*}
\|p_j(t)\|&\le\|p_j(t_n)\|+2^{-n}\le\|p_j(x_n)\|+2^{-n}\\
&\le\max\bigl(|p_j(0)|,\max_{k\le n,\,\lambda\in\Lambda_n}\|p_j(\Theta_k(\lambda))\|\bigr)+2\cdot2^{-n}\\
&\le\|p_j(\pi(t_n))\|+2\cdot2^{-n}\le\|p_j(\pi(t))\|+3\cdot2^{-n}.
\end{align*}
For $n\to\infty$ we get $\|p_j(t)\|\le\|\tilde\pi(p_j(t))\|$ for all $j$. The elements $p_j(t)$ are dense in $C^*(t,1)$.
\end{proof}

\section{There are no nontrivial invariant subspaces}\label{sec:end}

In this section we complete the proof of Theorem~\ref{thm:rep}. The argument is that of \cite[Section~5]{A5}; the summands $M_n$ and the difference between $\pi(t_n)$ and $T_n$ need some additional attention.

Let $P_n$ be the orthogonal projection of $H$ onto $F_n$. For $m\ge1$ let $V_m^\pm:F_m\to F_{m-1}$ be the maps $V^\pm$ of Section~\ref{sec:step} for $F_m=F_{m-1}^D\oplus M_{m-1}$. By~\eqref{eq:embed}
\begin{equation}\label{eq:V}
V_m^\pm b=b\quad(b\in F_{m-1}),\qquad\tfrac12\sum_\pm\|V_m^\pm v\|^2\le\|v\|^2\quad(v\in F_m),
\end{equation}
and for $G_-,G_+\in\cB(F_{m-1})$
\begin{equation}\label{eq:Vdiag}
\tfrac12\sum_\pm(V_m^\pm)^*G_\pm V_m^\pm=\diag(G_-,G_+).
\end{equation}
By~\eqref{eq:tau}
\begin{equation}\label{eq:gammasum}
\sum_{m>n}\gamma_m\le\mu_n/4\qquad(n\ge0).
\end{equation}

\begin{lemma}\label{lem:split}
Let $n\ge0$ and $G_-,G_+\in I_1(T_n)$. There is a polynomial $q\in z^2\C[z]$ with $\|q(x_{n+1})\|\le1$ in $E_{n+1}$ and $\|q(T_{n+1})-\diag(G_-,G_+)\|\le\gamma_{n+1}$.
\end{lemma}

\begin{proof}
Let $q$ be the polynomial in Proposition~\ref{prop:step}(c) for the step from $n$ to $n+1$. The element $q(x_{n+1})$ consists of $q(x_n)$ and of the function $\lambda\mapsto q(s_\lambda)$. We have $q(x_n)=0$, because $q$ is divisible by $z^{d_n}$ and $x_n^{d_n}=0$, and $\|q(s_\lambda)\|\le1$ for all $\lambda$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rep}]
By Lemma~\ref{lem:quasi} it remains to show that $T$ has no nontrivial closed invariant subspace. Suppose that $\cM$ is such a subspace. Choose unit vectors $\xi\in\cM$ and $\zeta\perp\cM$. Then $\ip{q(T)\xi}\zeta=0$ for all polynomials $q$. Fix $n\ge1$ such that the vectors $a=P_{n-1}\xi$ and $b=P_{n-1}\zeta$ satisfy $\|\xi-a\|,\|\zeta-b\|\le\frac18$. For $m>n$ let $v=P_m\xi$, $w=P_m\zeta$ and $\delta_m=\|\xi-v\|+\|\zeta-w\|$. Then $\delta_m\to0$ as $m\to\infty$, and $\|v-a\|,\|w-b\|\le\frac18$.

\emph{Step 1.} For $s=(s_{n+1},\dots,s_m)\in\{-,+\}^{m-n}$ let $V^s=V_{n+1}^{s_{n+1}}\cdots V_m^{s_m}:F_m\to F_n$, and let $\E_s$ denote the mean over all $s$. By~\eqref{eq:V} $\E_s\|V^su\|^2\le\|u\|^2$ for $u\in F_m$, and $V^sa=a$. So $\E_s\|V^sv-a\|^2\le\frac1{64}$, and $\|V^sv-a\|\ge\frac14$ holds for at most a quarter of all $s$. The same is true for $w$ and $b$. For all other $s$, that is, for at least half of all $s$, we have $\|V^sv\|\le\frac54$ and, since $V_n^-a=a$,
\[
\|V_n^-V^sv\|\ge\|a\|-\tfrac{\sqrt2}4\ge\tfrac78-\tfrac{\sqrt2}4>\tfrac12 ,
\]
and in the same way $\|V^sw\|\le\frac54$ and $\|V_n^+V^sw\|>\frac12$. For these $s$ Proposition~\ref{prop:step}(b), for the step from $n-1$ to $n$, gives $G_s\in I_1(T_n)$ with $\RE\ip{G_sV^sv}{V^sw}\ge\mu_n$. For the remaining $s$ let $G_s=0$. Then
\[
C=\E_s(V^s)^*G_sV^s\in\cB(F_m)\qquad\text{satisfies}\qquad\RE\ip{Cv}w\ge\mu_n/2 .
\]

\emph{Step 2. Let $m>n$, let $G_s\in I_1(T_n)$ for $s\in\{-,+\}^{m-n}$, and let $C=\E_s(V^s)^*G_sV^s$. There is $q_m\in z^2\C[z]$ with $\|q_m(x_m)\|\le1$ and $\|q_m(T_m)-C\|\le\gamma_{n+1}+\dots+\gamma_m$.} We use induction on $m$. Sorting by $s_m$ and using~\eqref{eq:Vdiag} we get $C=\diag(C_-,C_+)$, where $C_\pm=\E_{s'}(V^{s'})^*G_{(s',\pm)}V^{s'}$ are operators of the same form on $F_{m-1}$. If $m=n+1$, then $C_\pm\in I_1(T_n)$, and we apply Lemma~\ref{lem:split} to $G_\pm=C_\pm$. If $m>n+1$, then by the induction hypothesis there are $G_\pm\in I_1(T_{m-1})$ with $\|G_\pm-C_\pm\|\le\gamma_{n+1}+\dots+\gamma_{m-1}$, and we apply Lemma~\ref{lem:split} to them. In both cases we use that $\|\diag(G_--C_-,G_+-C_+)\|=\max\|G_\pm-C_\pm\|$. Since $T_m=\Theta_m(1)$, we have $\|q_m(T_m)\|\le\|q_m(x_m)\|\le1$, so $q_m(T_m)\in I_1(T_m)$.

\emph{Step 3.} Let $q_m$ be as in Step~2 for the family of Step~1, let $G=q_m(T_m)\in I_1(T_m)$ and $q=z^2p_G$. Then $(q-q_m)(T_m)=0$. Since $(F_m,T_m)$ is a block of dimension $d_m$, $z^{d_m}$ divides $q-q_m$, and $q(x_m)=q_m(x_m)$ because $x_m^{d_m}=0$. Hence $\|q(\pi(t_m))\|\le\|q(x_m)\|\le1$. By~\eqref{eq:lip}, \eqref{eq:limit} and~\eqref{eq:tau}
\[
\|q(T)-q(\pi(t_m))\|\le2L_m\|t-t_m\|\le8L_m\tau_{m+1}\le\gamma_{m+1}.
\]
The operator $q(\pi(t_m))$ commutes with $P_m$ and agrees with $G$ on $F_m$. So
\[
\bigl|\ip{q(\pi(t_m))\xi}\zeta-\ip{Gv}w\bigr|=\bigl|\ip{q(\pi(t_m))(\xi-v)}{\zeta-w}\bigr|\le\delta_m .
\]
Together with Steps~1 and~2 and~\eqref{eq:gammasum} this gives
\[
\RE\ip{q(T)\xi}\zeta\ge\tfrac12\mu_n-(\gamma_{n+1}+\dots+\gamma_{m+1})-\delta_m\ge\tfrac14\mu_n-\delta_m .
\]
For large $m$ the right side is positive. This is a contradiction.
\end{proof}

\section{Algebras that contain the compact operators}\label{sec:compact}

\begin{proposition}\label{prop:transfer}
Let $H$ be an infinite-dimensional Hilbert space, and let $A\subseteq\cB(H)$ be a separable $C^*$-algebra that acts irreducibly on $H$ and is not of type~\textup{I}. There are an irreducible representation $\pi$ of $A$ on a separable infinite-dimensional Hilbert space $H'$ with $\pi(A)\cap\cK(H')=0$ and an extension of $\pi$ to a unital representation $\tilde\pi$ of $\tilde A=A+\C1\subseteq\cB(H)$ such that the following holds. If $t\in A$ and $\tilde\pi$ is isometric on $C^*(t,1)$, then $A$ contains an operator that is unitarily equivalent to $\pi(t)$.
\end{proposition}

\begin{proof}
Since $A$ is separable and irreducible, $H$ is separable. If $A\cap\cK(H)=0$, let $\pi$ and $\tilde\pi$ be the inclusions; then $\pi(t)=t$ belongs to $A$. Now suppose that $A\cap\cK(H)\ne0$. Then $\cK(H)\subseteq A$. Since $A$ is not of type~I, there is an irreducible representation $\pi$ of $A$ on a Hilbert space $H'$ whose image does not contain $\cK(H')$, and then $\pi(A)\cap\cK(H')=0$, see \cite[Section~4.1]{Dix77}. The space $H'$ is separable, and it is infinite-dimensional, because otherwise $\pi(A)=\cB(H')=\cK(H')$. The representation $\pi$ vanishes on $\cK(H)$. Otherwise its restriction to the ideal $\cK(H)$ would be irreducible, hence equivalent to the inclusion, and then $\pi$ would be equivalent to the inclusion of $A$, whose image contains $\cK(H)$. If $1\in A$, then $\tilde A=A$ and $\pi$ is unital; let $\tilde\pi=\pi$. If $1\notin A$, let $\tilde\pi(a+c)=\pi(a)+c$.

Let $t\in A$, and suppose that $\tilde\pi$ is isometric on $B=C^*(t,1)$. If $b\in B$ is compact, then $b\in\cK(H)\subseteq A$ and $\tilde\pi(b)=\pi(b)=0$, so $b=0$. By Lemma~\ref{lem:kad}(b), $\tilde\pi(B)$ contains no compact operator except $0$. So the inclusion of $B$ into $\cB(H)$ and $\tilde\pi|_B$ are two faithful unital representations of the separable $C^*$-algebra $B$, and no nonzero element of $B$ is mapped to a compact operator by either of them. By Voiculescu's theorem \cite{Voi76}, see \cite[Section~II.5]{Dav96}, there is a unitary $V:H'\to H$ such that $b-V\tilde\pi(b)V^*$ is compact for all $b\in B$. Hence $V\pi(t)V^*\in t+\cK(H)\subseteq A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $\pi$ and $\tilde\pi$ be as in Proposition~\ref{prop:transfer}. By Theorem~\ref{thm:rep} there is $t\in A$ such that $\pi(t)$ is quasinilpotent and has no nontrivial closed invariant subspace and $\tilde\pi$ is isometric on $C^*(t,1)$. By Proposition~\ref{prop:transfer} $A$ contains an operator that is unitarily equivalent to $\pi(t)$.
\end{proof}

\section{Compact lattices}\label{sec:lattices}

In this section we prove Theorem~\ref{thm:B}. Let $X$ be a compact ordered lattice with at least two elements. As before, $\pi$ is an irreducible representation of a separable $C^*$-algebra $A$ on a separable infinite-dimensional Hilbert space $H$ with $\pi(A)\cap\cK(H)=0$, and $\tilde A$, $\tilde\pi$ are as in Section~\ref{sec:constr}. By Proposition~\ref{prop:transfer} it suffices to prove the following theorem.

\begin{theorem}\label{thm:replat}
There is an element $t\in A$ such that $T=\pi(t)$ is a quasinilpotent contraction, $\tilde\pi$ is isometric on $C^*(t,1)$, and there is a bijection $z\mapsto H_z$ of $X$ onto $\Lat T$ that is an isomorphism of ordered sets and a homeomorphism, with $\dim(H_b\ominus H_a)=\infty$ whenever $a<b$ in $X$.
\end{theorem}

In \cite{Tom26c} an operator on $\ell^2$ with this lattice was constructed as a limit of operators on finite-dimensional spaces. We combine that construction with the one in Section~\ref{sec:constr}. For this we have to estimate the polynomials in \cite{Tom26c} along paths, and we have to add further summands. We use the results of \cite[Sections~2, 3 and~6]{Tom26c}, where only one line in the proof of \cite[Proposition~6.2(d)]{Tom26c} has to be changed, and we modify \cite[Sections~4, 5 and~7]{Tom26c}. The parts of \cite{Tom26c} that concern the commutant, reflexive operators and prescribed spectra are not needed; so we take the set $\Sigma$ there to be $\{0\}$, all normal operators $M$ there to be $0$, and we omit the space $\mathsf N$ and part~(e) in \cite[Proposition~4.6]{Tom26c}.

\subsection{Notation}
Let $\cL$ be a finite lattice with least element $\bot$ and greatest element $\top$, $\bot\ne\top$, and let $\Omega(\cL)=\{(i,j)\in\cL\times\cL:i\not\le j\}$. An \emph{array} over $\cL$ is a finite-dimensional Hilbert space $F$ with a decomposition $F=\dot\sum_{(i,j)\in\Omega(\cL)}F_{ij}$ into a direct sum of subspaces, the \emph{blocks}, which need not be orthogonal and some of which may be $0$. (They should not be confused with the blocks $(K,t)$ of Section~\ref{sec:step}.) For $a\in\cL$ let $F_-[a]$ be the sum of the blocks with $i\le a$ and $F_+[a]$ the sum of the blocks with $a\not\le j$; then $F_-[a]\subseteq F_+[a]$. A \emph{level} over $\cL$ is an array $F$ with an operator $S$ on $F$ such that $\|S\|<1$, all blocks have the same dimension $d\ge3$, and $S$ leaves every block invariant and is nilpotent and cyclic on it. Let $\cJ(F)$ be the set of all operators $G$ on $F$ such that for every $(i,j)$ there is $g_{ij}\in z^2\C[z]$ with $G|_{F_{ij}}=g_{ij}(S|_{F_{ij}})$, and let $\cJ(F)_1=\{G\in\cJ(F):\|G\|\le1\}$.

For $d\ge3$ let $\D=\C[z]/(z^d)$. For $0<h<1$ an \emph{$h$-space} is an orthogonal sum of finitely many copies of $\D$ with the norm for which $1,z,\dots,z^{d-1}$ are orthogonal and $\|z^l\|=h^l$. The multiplication by $z$ on an $h$-space has norm at most $h$, and the multiplication by elements of $z^2\D$, possibly different ones on different copies, has norm at most $c_0h^2/(1-h)$ if all coefficients of these elements have modulus at most $c_0$.

For a polynomial $q(z)=\sum_jc_jz^j$ let $|q|_1=\sum_jj|c_j|$. Then $\|q(R)-q(S)\|\le|q|_1\|R-S\|$ for contractions $R$ and $S$.

\subsection{Joining copies along a path}
The next three lemmas replace \cite[Lemmas~4.3, 4.4 and~4.5]{Tom26c}. For an operator $B$ on $F$ let $B^{\oplus m}$ be the orthogonal sum of $m$ copies of $B$ on $F^m$; the elements of $F^m$ are written $\xi=(\xi_0,\dots,\xi_{m-1})$.

\begin{lemma}\label{lem:chain}
Let $B$ be a cyclic nilpotent operator on a Hilbert space $F$ of dimension $r$, and let $\tau>0$, $\|B\|+\tau<1$. For all sufficiently large $m$ there are operators $\sY$ and $R$ on $F^m$ such that the operators $W_\varsigma=B^{\oplus m}+\varsigma R$ satisfy
\[
W_\varsigma^r=\varsigma\sY,\quad W_\varsigma^{rm}=0\quad(\varsigma\in\R),\qquad\|\sY\|\le\|B\|+\tau,\quad\|\sY-\diag(-B,0,\dots,0,B)\|\le2\tau .
\]
If $\varsigma\ne0$, then $W_\varsigma$ is cyclic, and if moreover $\xi\in F^m$ and $\xi_0\ne0$, then every vector $(0,\dots,0,x)$ with $x\in F$ is of the form $q(W_\varsigma)\xi$ with $q\in z^2\C[z]$.
\end{lemma}

\begin{proof}
Except for the last statement this was shown in the proof of Proposition~\ref{prop:step}, with $K=F$, $t=B$, $D=m$, $\sY=y$ and $W_\varsigma=S(\varsigma)$. All sufficiently large $m$ are possible, because further numbers $u_j=0$ can be inserted between $u_0$ and $u_{D-1}$. The last statement was shown for $\varsigma=\eps$ and $M=0$ in part~(b) of the proof of Proposition~\ref{prop:step}, and the argument holds for all $\varsigma\ne0$.
\end{proof}

\begin{lemma}\label{lem:two}
Let $B$ be a cyclic nilpotent operator on a Hilbert space $F$ of dimension $r\ge3$ with $\|B\|<1$, and let $K\ge1$ and $0<\zeta<1$. There are $m\ge2$, operators $W(\lambda)$ on $F^m$, $0\le\lambda\le1$, that depend on $\lambda$ in an affine way, with
\[
W(0)=B^{\oplus m},\qquad\|W(\lambda)-B^{\oplus m}\|<\zeta,\qquad W(\lambda)^{rm}=0,
\]
such that $W=W(1)$ is cyclic, and a bounded subset $\cQ$ of a finite-dimensional space of polynomials in $z^{r+1}\C[z]$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $p_1,p_2\in z^2\C[z]$ and $\|p_1(B)\|,\|p_2(B)\|\le K$, then there is $q\in\cQ$ such that for all $\lambda\in[0,1]$ the operator $q(W(\lambda))$ differs in norm by less than $\zeta$ from the operator on $F^m$ that acts as
\[
\tfrac12(\lambda^2+\lambda)p_1(B)+\tfrac12(\lambda^2-\lambda)p_2(B)\quad\text{and}\quad\tfrac12(\lambda^2-\lambda)p_1(B)+\tfrac12(\lambda^2+\lambda)p_2(B)
\]
on the first and on the last summand, respectively, and as $0$ on the other summands.
\item If $\xi\in F^m$ and $\xi_0\ne0$, then every vector $(0,\dots,0,x)$ with $x\in F$ is of the form $q(W)\xi$ with $q\in z^2\C[z]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\tau>0$ be small, take $m$, $\sY$ and $R$ from Lemma~\ref{lem:chain}, choose $\varsigma>0$ with $\|\varsigma R\|<\tau$, and let $W(\lambda)=W_{\lambda\varsigma}$. So $W(\lambda)^r=\lambda\varsigma\sY$. We may assume that the operators $W(\lambda)$, $\sY$ and $Z=\diag(-B,0,\dots,0,B)$ are contractions. Write $p_\nu(B)=\sum_{l=2}^{r-1}b_{l,\nu}B^l$. The numbers $b_{l,\nu}$ are bounded by a constant that depends only on $B$ and $K$. Let
\[
q(z)=\sum_{l=2}^{r-1}\Bigl(b_{l,1}\cdot\tfrac12\bigl(\varsigma^{-2}z^{l+2(r-1)}-\varsigma^{-1}z^{l+(r-1)}\bigr)+b_{l,2}\cdot\tfrac12\bigl(\varsigma^{-2}z^{l+2(r-1)}+\varsigma^{-1}z^{l+(r-1)}\bigr)\Bigr).
\]
All exponents are at least $r+1$. For $n\in\{1,2\}$ and $l\ge2$ we have $\varsigma^{-n}W(\lambda)^{l+(r-1)n}=\lambda^nW(\lambda)^{l-n}\sY^n$, and this differs by at most $(l+n)\tau$ from $\lambda^n(B^{\oplus m})^{l-n}Z^n$, which acts as $(-\lambda)^nB^l$ on the first summand, as $\lambda^nB^l$ on the last one and as $0$ on the others. This gives~(a) with an error of at most $\tau\sum_l(|b_{l,1}|+|b_{l,2}|)(l+2)$, which is less than $\zeta$ if $\tau$ is small. Part~(b) is contained in Lemma~\ref{lem:chain}.
\end{proof}

\begin{lemma}\label{lem:many}
Let $d\ge3$, let $\cV$ be an $h$-space for some $h\in(0,1)$, and let $c_0\ge1$ and $0<\zeta\le1-h$. There are an $h$-space $\cV_0$, a continuous and piecewise affine path $W(\lambda)$, $0\le\lambda\le1$, of operators on the orthogonal sum $\cV_*=\cV_1\oplus\cV_2\oplus\cV_0$, where $\cV_1$ and $\cV_2$ are copies of $\cV$, and a bounded subset $\cQ$ of a finite-dimensional space of polynomials in $z^{d+1}\C[z]$ such that $W(0)$ is the multiplication by $z$, $\|W(\lambda)-W(0)\|<\zeta$ and $W(\lambda)^{\dim \cV_*}=0$ for all $\lambda$, and $W=W(1)$ is cyclic, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a function $\rho:[0,1]\to[0,1]$ with $\rho(1)=1$ and the following property. Let an element $g_c\in z^2\D$ whose coefficients have modulus at most $c_0$ be given for every copy $c$ of $\D$ in $\cV_1\oplus\cV_2$. For a copy $c$ in $\cV_1$ let $c'$ be the corresponding copy in $\cV_2$, and for $u\in[0,1]$ let $g_u$ be the operator on $\cV_*$ that acts as the multiplication by
\[
\tfrac12(u^2+u)g_c+\tfrac12(u^2-u)g_{c'}\ \text{ on }c\qquad\text{and by}\qquad\tfrac12(u^2-u)g_c+\tfrac12(u^2+u)g_{c'}\ \text{ on }c',
\]
and as $0$ on $\cV_0$. There is $q\in\cQ$ such that $\|q(W(\lambda))-g_{\rho(\lambda)}\|<\zeta$ for all $\lambda\in[0,1]$.
\item If the component of $\xi\in \cV_*$ in $\cV_1$ is not $0$, then every $y\in \cV_2$ is of the form $q(W)\xi$ with $q\in z^2\C[z]$.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~4.5]{Tom26c}. Choose $b\ge0$ such that $2^b$ is at least the number of copies of $\D$ in $\cV$. Let $\zeta'=\zeta/(b+1)$ and $K=1+c_0h^2/(1-h)$. Let $\cE_0=\D$ with the norm of an $h$-space and $Z_0$ the multiplication by $z$ on $\cE_0$. For $1\le n\le b+1$ let $\cE_n=\cE_{n-1}^{m_n}$, $W^{(n)}(\lambda)$, $Z_n=W^{(n)}(1)$ and $\cQ_n$ be the space, the path, its endpoint and the set of polynomials that Lemma~\ref{lem:two} gives for the operator $Z_{n-1}$ and for $K$ and $\zeta'$. All $\cE_n$ are $h$-spaces, and $\|Z_n-z\|<n\zeta'$, where $z$ also denotes the multiplication by $z$. The lemma can be applied, because $\|Z_{n-1}\|<h+n\zeta'\le1$. The only copy in $\cE_0$ is distinguished, and the distinguished copies in $\cE_n$ are the $2^n$ copies that are distinguished in the first or in the last summand $\cE_{n-1}$. As in \cite{Tom26c} one shows by induction for $n\ge1$: if $g$ acts on every distinguished copy in $\cE_n$ as the multiplication by an element of $z^2\D$ with coefficients of modulus at most $c_0$, and as $0$ on the other copies, then there is $q\in\cQ_n$ with $\|q(Z_n)-g\|<n\zeta'$.

Let $\cV_*=\cE_{b+1}$ and $\cQ=\cQ_{b+1}$. We identify $\cV_1$ and $\cV_2$ with sums of corresponding distinguished copies in the first and in the last summand $\cE_b$ of $\cV_*$, and $\cV_0$ is the sum of all other copies. The path consists of $b+1$ pieces. In the $n$-th piece it is the orthogonal sum of copies of $W^{(n)}(\lambda)$, $0\le\lambda\le1$, on $\cV_*$, which is an orthogonal sum of copies of $\cE_n$. So it leads from the multiplication by $z$, through the orthogonal sums of copies of $Z_1,\dots,Z_b$, to $W=Z_{b+1}$. In the $n$-th piece its distance from $z$ is less than $(n-1)\zeta'+\zeta'\le\zeta$, and its operators are nilpotent of order at most $\dim \cE_n$.

(a) The polynomials in $\cQ$ belong to $z^{r+1}\C[z]$ with $r=\dim \cE_b\ge d$. So they vanish on all operators in the first $b$ pieces, and there we put $\rho=0$; in the last piece let $\rho$ be its parameter. For the last piece let $\hat g_1$ and $\hat g_2$ be the operators on $\cE_b$ that act on the distinguished copies as the multiplications by the elements $g_c$ for the first and for the last summand, where $g_c=0$ for copies that do not belong to $\cV_1\oplus\cV_2$. There are $p_1,p_2\in z^2\C[z]$ with $\|p_\nu(Z_b)-\hat g_\nu\|\le b\zeta'$ and $\|p_\nu(Z_b)\|\le K$; for $b=0$ this is clear, and for $b\ge1$ we take them from $\cQ_b$. Let $q\in\cQ$ be the polynomial of Lemma~\ref{lem:two}(a) for $p_1,p_2$. Since $\frac12(\lambda^2+\lambda)+\frac12|\lambda^2-\lambda|=\lambda\le1$, the inequality holds in the last piece. Part~(b) follows from Lemma~\ref{lem:two}(b).
\end{proof}

\subsection{The step}
The next proposition replaces \cite[Proposition~4.6]{Tom26c}. An isometry $U:Y\to\tilde Y$ between arrays over $\cL'$ is \emph{compatible} if $UY_-[a]\subseteq\tilde Y_-[a]$ and $U^*\tilde Y_+[a]\subseteq Y_+[a]$ for all $a\in\cL'$. For the typed arrays in the proof we refer to \cite[Sections~3.2 and~3.3]{Tom26c}. The spaces $E$, $E''$, $E'$, the isometries $I_\kappa$ and the index sets $\mathcal A$ and $\mathcal K$ there are called $F$, $F''$, $F'$, $J_\nu$, $\cX$ and $\cS$ here.

\begin{proposition}\label{prop:next}
Let $(F,S)$ be a level over $\cL$ with blocks of dimension $d$. Let $\cL'$ be a finite lattice with $\bot\ne\top$, $\cX$ a nonempty finite set, $\varphi_\alpha:\cL'\to\cL$, $\alpha\in\cX$, increasing maps with $\varphi_\alpha(\bot)=\bot$ and $\varphi_\alpha(\top)=\top$, and let $s\in\{-,+\}$, $\varrho\in(0,1)$ and $0<\delta,\eps<1$ with $\delta\le1-\|S\|$. Let $\cS=\{1,2\}\times\cX$. There are an array $Y$ over $\cL'$ with $F^\cX\subseteq Y$, a Hilbert space $F''$ with a decomposition $F''=\dot\sum_{p\in\Omega(\cL')}F''_p$ into subspaces of the same dimension $d''>d$, isometries $j_1,j_2:Y\to F''$ with orthogonal ranges, a continuous and piecewise affine path $W''(\lambda)$, $0\le\lambda\le1$, of operators on $F''$, and constants $C,\theta>0$ with the following properties. For $\nu=(i,\alpha)\in\cS$ let $J_\nu:F\to F''$ be the isometry that maps $x$ to $j_iy$, where $y\in F^\cX$ has the component $x$ with the index $\alpha$ and all other components are $0$. Let
\[
\iota=|\cS|^{-1/2}\sum_{\nu\in\cS}J_\nu,\qquad\Gamma(G)=\sum_{\nu\in\cS}J_\nu GJ_\nu^*\quad(G\in\cB(F)).
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W''(0)=\Gamma(S)$, $\|W''(\lambda)-\Gamma(S)\|<\delta/2$ and $W''(\lambda)^{d''}=0$ for all $\lambda$. The operator $S''=W''(1)$ leaves all $F''_p$ invariant, and it is nilpotent and cyclic on them.
\item For every family $(G_\nu)_{\nu\in\cS}$ in $\cJ(F)_1$ there is $q\in z^{d+1}\C[z]$ with $|q|_1\le C$ and $\|q(W''(\lambda))\|\le1$ for all $\lambda$ such that the following holds. If $Q$ is a finite-dimensional Hilbert space, $\omega\in\cB(Q)$, $\omega^d=0$, $\|\omega\|\le1$, and if $S'$ is a contraction on $F''\oplus Q$ with $\|S'-S''\oplus\omega\|\le\theta$, then
\[
\|q(S')\|\le1\qquad\text{and}\qquad\Bigl\|q(S')-\sum_\nu J_\nu G_\nu J_\nu^*\Bigr\|<\delta .
\]
\item The isometry $2^{-1/2}(j_1+j_2):Y\to F''$ is compatible. Let $x\in F$ and $a\in\cL'$, and let $x'=|\cS|^{-1/2}\sum_{\nu=(i,\alpha)}J_\nu P_{F_s[\varphi_\alpha(a)]}x$. Then
\[
\dist(x',F''_-[a])\le\varrho\|x\|\qquad\text{and}\qquad\dist(\iota x-x',F''\ominus F''_+[a])\le\varrho\|x\| .
\]
\item There is $\mu>0$ with the following property. Let $x,y\in F''$ with $\|x\|,\|y\|\le1/\eps$, and suppose that for every $a\in\cL'$ the distance of $\sqrt2\,j_1^*x$ from $Y_-[a]$ or the distance of $\sqrt2\,j_2^*y$ from $Y\ominus Y_+[a]$ is at least $\eps$. Then there is an operator $G$ on $F''$ with $\|G\|\le1$ and $\RE\ip{Gx}y\ge\mu$ that acts on every $F''_p$ as $g_p(S'')$ with some $g_p\in z^2\C[z]$.
\end{enumerate}
\end{proposition}

\begin{proof}
We follow the proof of \cite[Proposition~4.6]{Tom26c} for $\Xi=\emptyset$, $R_0=0$, $W_0=W$ and without the space $\mathsf N$. Let $c_0\ge1$ be the number chosen there, and choose $h\in(0,1)$ with $h+c_0h^2/(1-h)\le\delta/8$. Let $Y=F^\cX\oplus Y^\circ$ be the typed array of \cite[Lemma~3.1]{Tom26c}, where $Y^\circ$ is an $h$-space, let $|\cdot|$ be the second norm on $Y$, for which $Y$ is an $h$-space, and let $\cG_1$ and $\cG_2$ be the spaces constructed there; each of them is, as a vector space, a sum of copies of $Y$ with the indices $p\in\Omega(\cL')$. Let $\zeta>0$ be small, and let $\cV_*$, $W(\lambda)$, $W$ and $\cQ$ be as in Lemma~\ref{lem:many} for $\cV=(Y,|\cdot|)$, $c_0$ and $\zeta$. The space $F''$ is the orthogonal sum of $\cG_1$, $\cG_2$ and of copies $(\cV_0)_p$ of $\cV_0$, $p\in\Omega(\cL')$, and $F''_p\cong \cV_1\oplus\cV_2\oplus\cV_0=\cV_*$ consists of the copies with the index $p$. For operators $G$ on $F''$ we have $\|G\|\le C_2^2|G|$ with a constant $C_2$ that does not depend on $\zeta$, where the norm $|\cdot|$ on $F''$ makes the spaces $F''_p$ orthogonal to each other.

Let $Z'$ be the multiplication by $z$ on $F''$. By part~(a) of the proof in \cite{Tom26c}, $Z'$ is the orthogonal sum of $\Gamma(S)$, on the sum of the ranges of the $J_\nu$, and of an operator $Z'_0$ of norm at most $h$ on the orthogonal complement. Moreover $Z'^d=0$. The path $W''$ consists of two parts. The first part is $\Gamma(S)\oplus\lambda Z_0'$, $0\le\lambda\le1$. In the second part $W''$ acts as $W(\lambda)$, $0\le\lambda\le1$, on every $F''_p\cong\cV_*$. This part leads from $Z'$ to the operator $S''$ that acts as $W$ on every $F''_p$.

(a) In the first part the distance from $\Gamma(S)$ is at most $h$, and the operators are nilpotent of order at most $d$. In the second part the distance from $Z'$ is at most $C_2^2\zeta$, and the operators are nilpotent of order at most $\dim \cV_*=d''$. So~(a) holds if $C_2^2\zeta\le\delta/8$. We have $d''\ge2\dim Y>d$.

(b) As in \cite{Tom26c} let $g^{(1)}$ and $g^{(2)}$ be the families of elements of $z^2\D$, with coefficients of modulus at most $c_0$, that act on $F^\cX$ as $\bigoplus_\alpha G_{(1,\alpha)}$ and $\bigoplus_\alpha G_{(2,\alpha)}$. For $u\in[0,1]$ let $g_u$ be the operator on $F''$ that acts on $\cG_1$ as $\frac12(u^2+u)g^{(1)}+\frac12(u^2-u)g^{(2)}$, on $\cG_2$ as $\frac12(u^2-u)g^{(1)}+\frac12(u^2+u)g^{(2)}$, and as $0$ on the spaces $(\cV_0)_p$. We apply Lemma~\ref{lem:many}(a) to these elements; the same polynomial and the same function $\rho$ can be used for all $p$, because $g^{(1)}$ and $g^{(2)}$ do not depend on $p$. So there is $q_0\in\cQ$ such that in the second part of the path $\|q_0(W''(\lambda))-g_{\rho(\lambda)}\|\le C_2^2\zeta$. In the first part $q_0(W''(\lambda))=0$, because $q_0$ is divisible by $z^{d+1}$.

For $i=1,2$ the space $\cG_i$ is the orthogonal sum of $j_iF^\cX$, $j_iY^\circ$ and $\cG_i\ominus j_iY$, and $g_u$ leaves these three subspaces invariant; in \cite{Tom26c} they are $\mathsf rE^{\mathcal A}$, $\mathsf rY^\circ$ and $\ker\mathsf c$. On $j_iF^\cX$ it is an orthogonal sum of operators $\frac12(u^2\pm u)G_{(1,\alpha)}+\frac12(u^2\mp u)G_{(2,\alpha)}$, whose norms are at most $u$. On the other two it acts as a family of elements of $z^2\D$ with coefficients of modulus at most $uc_0$ on spaces for which the norm of such an operator is at most $c_0h^2/(1-h)\le\delta/8$. Hence $\|g_u\|\le1$, and $g_1$ differs from $\sum_\nu J_\nu G_\nu J_\nu^*$ by at most $\delta/8$. If $C_2^2\zeta\le\delta/8$, then
\[
\|q_0(W''(\lambda))\|\le1+\tfrac\delta8\quad(0\le\lambda\le1),\qquad\Bigl\|q_0(S'')-\sum_\nu J_\nu G_\nu J_\nu^*\Bigr\|\le\tfrac\delta4 .
\]
Let $C$ be a bound for the numbers $|q|_1$, $q\in\cQ$, and let $\theta>0$ with $C\theta\le\delta/8$. For $S'$ as in~(b) we have $q_0(\omega)=0$ and therefore $\|q_0(S')-\sum_\nu J_\nu G_\nu J_\nu^*\|\le3\delta/8$. So $q=q_0/(1+3\delta/8)$ has the required properties; note that $(1+\frac\delta8)/(1+\frac{3\delta}8)\le1$.

The proofs of~(c) and~(d) in \cite{Tom26c} apply without the space $\mathsf N$; in~(d) one uses Lemma~\ref{lem:many}(b).
\end{proof}

\emph{Additional summands.} Let $Q=\bigoplus_{p\in\Omega(\cL')}N_p$ be an orthogonal sum of finite-dimensional Hilbert spaces of the same dimension, possibly $0$, and let $\omega=\bigoplus_p\omega_p$ with $\omega_p\in\cB(N_p)$, $\omega_p^d=0$ and $\|\omega\|<1$. Let $F'=F''\oplus Q$, $F'_p=F''_p\oplus N_p$ and $d'=\dim F'_p$. For every $p$ we choose a basis $b,S''b,S''^2b,\dots$ of $F''_p$ and a Jordan basis of $N_p$ for $\omega_p$, and we arrange these chains in a sequence that begins with the basis of $F''_p$. Let $\Delta$ be the operator on $F'$ that maps, for every $p$, the last vector of each chain in $F'_p$ except the last chain to a positive multiple of the first vector of the next chain, and all other vectors of these bases to $0$. We choose the multiples so small that $\|\Delta\|<\min(\theta,\delta/4)$ and that $S'=S''\oplus\omega+\Delta$ has norm less than $1$. Then $S''\oplus\omega+\lambda\Delta$ is nilpotent on every $F'_p$ for $0\le\lambda\le1$, and $S'$ is nilpotent and cyclic there. So $(F',S')$ is a level over $\cL'$. Since the $N_p$ are orthogonal to $F''$, Proposition~\ref{prop:next}(c) holds with $F'$ in place of $F''$. If all $N_p$ are $0$, then $F'=F''$ and $S'=S''$. Let
\begin{equation}\label{eq:path}
\Theta(\lambda)=W''(2\lambda)\oplus\omega\quad(0\le\lambda\le\tfrac12),\qquad \Theta(\lambda)=S''\oplus\omega+(2\lambda-1)\Delta\quad(\tfrac12\le\lambda\le1).
\end{equation}
This path leads from $\Gamma(S)\oplus\omega$ to $S'$. It is Lipschitz continuous,
\begin{equation}\label{eq:pathprop}
\|\Theta(\lambda)-\Theta(0)\|<\delta,\qquad\Theta(\lambda)^{d'}=0\qquad(0\le\lambda\le1),
\end{equation}
and all $\Theta(\lambda)$ are contractions, since $\|W''(\lambda)\|\le\|S\|+\delta/2<1$, $\|\omega\|<1$ and $\|S'\|<1$. By Proposition~\ref{prop:next}(b) and since $q(\omega)=0$, the polynomials $q$ there satisfy
\begin{equation}\label{eq:pathbound}
\|q(\Theta(\lambda))\|\le1\qquad(0\le\lambda\le1).
\end{equation}

\subsection{The recursion}
Let $(\eta_j)$ and $(p_j)$ be as in Section~\ref{sec:constr}. The finite lattices $\cL_n$, the signs $s_n$ and the numbers $\delta_n,\eps_n,\varrho_n,\eta_{n+1},c_n,\Lambda_n$ are chosen as in \cite[Section~5.1]{Tom26c}; we write $\bar\Lambda_n$ and $\bar\eta_{n+1}$ for the numbers $\Lambda_n$ and $\eta_{n+1}$ there. The number $\bar\Lambda_n$ is the maximum of $n+1$, $c_n$, $\sum_{k<d_n}(n+1)^{k+1}$, for $n\ge1$ also of $\bar\Lambda_{n-1}$ and $C_{n-1}/\eps_{n-1}$, and for odd $n$ also of $(\mu_{n-1}\eps_{n-1}^2)^{-1}$. The number $c_n$ has the properties (5.2) and~(5.3) of \cite{Tom26c}. We construct levels $(F_n,S_n)$ over $\cL_n$ with $F_n\subseteq H$ and algebras $E_n\in\cN$; now $E_{-1}=\{0\}$ and $E_n=\Cyl(\sigma_{n-1})$ with $\sigma_{n-1}:E_{n-1}\to\cB(F_n)$ for $n\ge0$, so the elements of $E_n$ are families $(f_0,\dots,f_n)$. The data of stage $n$ are the following; here $d_n$ is the dimension of the blocks of $F_n$ and not of $F_n$ itself.
\begin{itemize}
\item A level $(F_n,S_n)$ over $\cL_n$ with blocks of dimension $d_n$, the algebra $E_n$, and an element $x_n=(\Theta_0,\dots,\Theta_n)\in E_n$ with $x_n^{d_n}=0$, $\|x_n\|<1$ and $\Theta_n(1)=S_n$, where the $\Theta_k$ are Lipschitz continuous with constants $\ell_k$. If $n\ge2$ is even, then $\dist(\eta_j,F_n)\le2^{-n}$ for $j\le n$.
\item The numbers of \cite[Section~5.1]{Tom26c}, where we require in addition that $\delta_n\le\frac14(1-\|x_n\|)$, so that $\delta_n\le1-\|S_n\|$ as in Proposition~\ref{prop:next}, that $\delta_n\le\delta_{n-1}/2$ if $n\ge1$, and that~\eqref{eq:pj} holds for all contractions $a,b$ with $\|a-b\|\le4\delta_n$. A number $m_n>0$ and a finite set $\Lambda_n\subset[0,1]$ such that every point of $[0,1]$ has distance at most $m_n$ from $\Lambda_n$, such that $m_n\max_{k\le n}\ell_k\le\delta_n$, and such that the second condition in~\eqref{eq:net} holds.
\item A $*$-homomorphism $\psi_n:E_n\to A_{F_n}$ with $r_{F_n}\circ\psi_n=\ev_{n,1}$ and with the second property in~\ref{H3}, for $0\le k\le n$ and $\lambda\in\Lambda_n$.
\end{itemize}
Let $t_n=\psi_n(x_n)$. Then $F_n$ reduces $\pi(t_n)$, and $\pi(t_n)|_{F_n}=S_n$.

For $n=0$ let $F_0$ be a subspace of dimension $3$ that contains $\eta_1$, let $S_0$ be $\frac18$ times the forward shift with respect to an orthonormal basis, with one block, and let $\Theta_0(\lambda)=\lambda S_0$. So $E_0=C_0((0,1],\cB(F_0))$. The homomorphism $\psi_0$ is obtained as in the third and fourth part of the step in Section~\ref{sec:constr} from the zero homomorphism of $\{0\}$ and from the representation $\kappa'=0$ on a space of dimension $3|\Lambda_0|+1$; condition~\eqref{eq:contained} is trivial for the algebra $\{0\}$.

\emph{The step.} When the data of stage $n$ are known, we choose $\cL_{n+1}$ and the maps $\varphi_\alpha$ by \cite[Proposition~2.2]{Tom26c} as in \cite[Section~5.1]{Tom26c}, and we apply Proposition~\ref{prop:next} to $(F_n,S_n)$, $s=s_n$, $\varrho=\varrho_n$, $\delta=\delta_n$ and $\eps=\eps_n$. The objects that we obtain carry the index $n$: $\cS_n$, $F''_n$, $J_\nu$, $\iota_n$, $\Gamma_n$, $W''_n$, $S''_n$, $C_n$, $\theta_n$ and $\mu_n$. They do not depend on $\psi_n$. Let $O_n$ be the orthogonal complement in $F''_n$ of the sum of the ranges of the $J_\nu$, and let $\sigma=r_{F_n}\circ\psi_n$. We apply Lemma~\ref{lem:copies} to $\psi_n$, $F_n$, $\cG=\{x_n\}$ and
\[
\kappa=\sigma^{(|\cS_n|-1)}\oplus0_{O_n}\oplus\bigoplus_{k\le n,\,\lambda\in\Lambda_n}\ev_{k,\lambda}\oplus0,
\]
where $0_{O_n}$ is the zero representation on $O_n$.
\begin{itemize}
\item If $n$ is even, we take the finite set of vectors in Lemma~\ref{lem:copies} to be empty. Let $\psi_n'$ be the homomorphism obtained, and let $F_{n+1}\subseteq H$ be the sum of $F_n$, of its $|\cS_n|-1$ copies and of the subspace that belongs to $0_{O_n}$. All spaces $N_p$ are $0$.
\item If $n$ is odd, we take this set to be $\{\eta_1,\dots,\eta_{n+1}\}$, and $\delta\le2^{-n-1}$ in the lemma. Let $\widehat F$ be the space and $\widehat\psi$ the homomorphism obtained, $M$ the orthogonal complement in $\widehat F$ of the $|\cS_n|$ copies of $F_n$ and of the subspace that belongs to $0_{O_n}$, and $\omega_M=\pi(\widehat\psi(x_n))|_M$. Then $\omega_M^{d_n}=0$ and $\|\omega_M\|\le\|x_n\|<1$. We fix $p_0\in\Omega(\cL_{n+1})$ and apply Lemma~\ref{lem:copies} once more, to $\widehat\psi$ and $\widehat F$, with the empty set of vectors and with the zero representation on a space of dimension $(|\Omega(\cL_{n+1})|-1)\dim M$. Condition~\eqref{eq:contained} holds, because $\widehat F$ contains a nonzero subspace that reduces $\pi\circ\widehat\psi$ and on which this representation is $0$. The restriction of the representation to $\widehat F$ does not change. This gives pairwise orthogonal spaces $N_p$, $p\ne p_0$, of the dimension $\dim M$ on which the representation is $0$. Let $\psi_n'$ be the resulting homomorphism, $N_{p_0}=M$, $\omega_{p_0}=\omega_M$, $\omega_p=0$ for $p\ne p_0$, and let $F_{n+1}$ be the sum of $\widehat F$ and of the spaces $N_p$, $p\ne p_0$.
\end{itemize}
In both cases $F_{n+1}$ reduces $\pi\circ\psi_n'$. The sum of the $|\cS_n|$ copies of $F_n$ is identified with the sum of the ranges of the $J_\nu$, that is, with $F_n\otimes\C^{\cS_n}$, by a unitary of the form $1\otimes O$ as in Section~\ref{sec:constr}, such that the inclusion $F_n\subseteq F_{n+1}$ becomes $\iota_n$. So $F_{n+1}=F''_n\oplus Q_n$ with $Q_n=\bigoplus_pN_p$, and $\sigma_n=r_{F_{n+1}}\circ\psi_n'$ satisfies $\sigma_n(x_n)=\Gamma_n(S_n)\oplus\omega_n$ with $\omega_n=\bigoplus_p\omega_p$.

Let $S_{n+1}=S'$ and $\Theta_{n+1}=\Theta$ be the operator and the path in~\eqref{eq:path}, let $E_{n+1}=\Cyl(\sigma_n)$ and $x_{n+1}=(x_n,\Theta_{n+1})$. By~\eqref{eq:pathprop} $\|\Theta_{n+1}(\lambda)\|\le\|x_n\|+\delta_n<1$, and $x_{n+1}^{d_{n+1}}=0$ since $d_{n+1}\ge d_n$. We choose the numbers and the set $\Lambda_{n+1}$ of stage $n+1$. Finally $\psi_{n+1}$ is obtained from $\psi_n'$ as in the third and fourth part of the step in Section~\ref{sec:constr}. For even $n$ the subspaces on which $\pi\circ\psi_n'$ is equivalent to the representations $\ev_{k,\lambda}$ are not contained in $F_{n+1}$. This does not matter, because~\eqref{eq:contained} requires only that they reduce $\pi\circ\psi_n'$. Lemmas~\ref{lem:copies} and~\ref{lem:attach} are applied at most four times in one step. With errors of at most $\delta_n/4$ we have
\begin{equation}\label{eq:tnlat}
\|t_{n+1}-t_n\|\le\max\bigl(\delta_n,m_n\max_{k\le n}\ell_k\bigr)+\delta_n\le2\delta_n .
\end{equation}
Let $\bar\gamma_n=\sum_{m\ge n}\delta_m\le2\delta_n$; this is the number $\gamma_n$ of \cite{Tom26c}. The limit $t=\lim_nt_n\in A$ exists, and $\|t-t_n\|\le2\bar\gamma_n\le4\delta_n$. The union of the $F_n$ is dense in $H$ because of the steps with odd $n$. As in Lemma~\ref{lem:quasi}, $\tilde\pi$ is isometric on $C^*(t,1)$, and $T=\pi(t)$ is quasinilpotent, since $2\bar\gamma_n\bar\Lambda_n\le\frac12$ by \cite[(5.5)]{Tom26c}.

\begin{lemma}\label{lem:cert}
Let $n\ge0$, and let $q$ be the polynomial in Proposition~\textup{\ref{prop:next}(b)} for the step from $n$ to $n+1$ and a family in $\cJ(F_n)_1$. Then $\|q(x_{n+1})\|\le1$, and for $v,w\in H$ and the projection $P_{n+1}$ onto $F_{n+1}$
\[
\bigl|\ip{q(T)v}w-\ip{q(S_{n+1})P_{n+1}v}{P_{n+1}w}\bigr|\le2\eps_n\|v\|\|w\|+\|v-P_{n+1}v\|\|w-P_{n+1}w\| .
\]
\end{lemma}

\begin{proof}
The element $q(x_{n+1})$ consists of $q(x_n)$, which is $0$ because $q$ is divisible by $z^{d_n}$, and of the function $\lambda\mapsto q(\Theta_{n+1}(\lambda))$. So the first statement follows from~\eqref{eq:pathbound}. We have $\|q(T)-q(\pi(t_{n+1}))\|\le2C_n\bar\gamma_{n+1}\le2\eps_n$, since $\bar\Lambda_{n+1}\ge C_n/\eps_n$. The operator $q(\pi(t_{n+1}))$ is the image of $q(x_{n+1})$ under $\pi\circ\psi_{n+1}$. So its norm is at most $1$, it commutes with $P_{n+1}$, and it agrees with $q(S_{n+1})$ on $F_{n+1}$.
\end{proof}

\subsection{The lattice}
\begin{proof}[Proof of Theorem~\ref{thm:replat}]
\emph{The subspaces.} The spaces $F_n$ with the embeddings $\iota_n$ take the place of the spaces $E_n$ in \cite[Section~6]{Tom26c}. The arguments there use only \cite[Proposition~2.2]{Tom26c}, part~(c) of the step, the inequalities for $c_n$, $\varrho_n$ and $\bar\eta_{n+1}$ in \cite[Section~5.1]{Tom26c}, that $\bigcup_nF_n$ is dense, and that $d_n\to\infty$. The operator $T$ occurs only in the proof of \cite[Proposition~6.2(d)]{Tom26c}, where one uses that $S_nu_n\to Tu$ if $u_n\in F_n$ and $u_n\to u$. This holds here, since $S_nu_n=\pi(t_n)u_n$. So by \cite[Propositions~6.2 and~6.4]{Tom26c} there are subspaces $H_z\in\Lat T$, $z\in X$, such that $z\mapsto H_z$ is continuous, $H_a\subseteq H_b$ if and only if $a\le b$, $\dim(H_b\ominus H_a)=\infty$ if $a<b$, $H_a\cap H_b=H_{a\wedge b}$, and $H_a+H_b$ is dense in $H_{a\vee b}$.

\emph{There are no other invariant subspaces.} We show the statement of \cite[Proposition~7.1]{Tom26c}: if $v,w\in H$ and $\ip{q(T)v}w=0$ for all polynomials $q$, then there is $c\in X$ with $v\in H_c$ and $w\perp H_c$. We follow the proof there. The first part and Step~1 do not change. Step~1 uses Proposition~\ref{prop:next}(d) for an even number $n$, and for even $n$ there are no additional summands. In Step~2 one shows for all $m>n$ and all $x,y\in F_m$ that there is $U\in\cJ(F_m)_1$ with the inequality \cite[(7.2)]{Tom26c}. The induction there gives for $m>n+1$ an operator $U=q(S_m)$, where $q$ is the polynomial in Proposition~\ref{prop:next}(b) for the step from $m-1$ to $m$ and a family in $\cJ(F_{m-1})_1$; note that $q(S_m)\in\cJ(F_m)_1$. In Step~3 let $m>n+1$, $v_m=P_mv$ and $w_m=P_mw$, and let $U_m=q_m(S_m)$ be the operator of Step~2 for $v_m$ and $w_m$. Since $\ip{q_m(T)v}w=0$, Lemma~\ref{lem:cert} gives
\[
|\ip{U_mv_m}{w_m}|\le2\eps_{m-1}\|v\|\|w\|+\|v-v_m\|\|w-w_m\|\longrightarrow0\qquad(m\to\infty),
\]
and the contradiction follows as in \cite{Tom26c}. The rest of the proof of \cite[Theorem~1.1]{Tom26c} at the end of \cite[Section~7]{Tom26c}, which shows that $\Lat T=\{H_z:z\in X\}$ and that $z\mapsto H_z$ is a homeomorphism, applies without change.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $\pi$ and $\tilde\pi$ be as in Proposition~\ref{prop:transfer}, and let $t$ be as in Theorem~\ref{thm:replat}. By Proposition~\ref{prop:transfer} $A$ contains an operator that is unitarily equivalent to $\pi(t)$.
\end{proof}

\section{Proofs of the corollaries}\label{sec:cor}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
(a) Since $A$ is not of type~I, there is an irreducible representation $\pi$ whose image does not contain $\cK(H_\pi)$. Then $\pi(A)\cap\cK(H_\pi)=0$, because an irreducible algebra that contains a nonzero compact operator contains all compact operators, see \cite[Section~4.1]{Dix77}. So $H_\pi$ is infinite-dimensional, and the algebra $\pi(A)$ is not of type~I. We apply Theorem~\ref{thm:B} to it.

(b) The algebra $C^*(S)$ is separable and acts irreducibly. So the statement follows from Theorem~\ref{thm:A}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
If $A$ is isomorphic to $\cK(\ell^2)$, then $\pi$ is equivalent to an isomorphism of $A$ onto $\cK(\ell^2)$. For a compact operator on $\ell^2$ let $\cC$ be a maximal chain of closed invariant subspaces. If $N\in\cC$ and $N_-$ is the closed span of the elements of $\cC$ that are properly contained in $N$, then $\dim(N\ominus N_-)\le1$ by \cite{AS54}, see \cite{Rin62}. So $\cC$ is infinite, because $\ell^2$ is infinite-dimensional.

Suppose that $A$ is not isomorphic to $\cK(\ell^2)$. The representation $\pi$ is faithful. So $\pi(A)$ is infinite-dimensional, and $H_\pi$ is an infinite-dimensional separable space. The set $\pi(A)\cap\cK(H_\pi)$ is an ideal of the simple algebra $\pi(A)$. If it were $\pi(A)$, then $\pi(A)=\cK(H_\pi)$, since $\pi(A)$ is irreducible, and $A$ would be isomorphic to $\cK(\ell^2)$. So $\pi(A)\cap\cK(H_\pi)=0$, and $\pi(A)$ is not of type~I. The statement follows from Theorem~\ref{thm:B}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:E}]
If $\Gamma$ has an abelian subgroup of finite index, then the dimensions of the irreducible unitary representations of $\Gamma$ are bounded by this index $k$, because $C^*(\Gamma)$ is isomorphic to a subalgebra of the algebra of $k\times k$ matrices over the commutative algebra $C^*(\Gamma_0)$, where $\Gamma_0$ is the abelian subgroup. An operator on a space of finite dimension at least two has an eigenvector. If $\Gamma$ has no such subgroup, then the $C^*$-algebra $C^*(\Gamma)$ is not of type~I by a theorem of Thoma \cite{Tho64}. Corollary~\ref{cor:C}(a) gives an irreducible representation of $C^*(\Gamma)$ on an infinite-dimensional space, and it comes from an irreducible unitary representation $\pi$ of $\Gamma$. The image of $C^*(\Gamma)$ is the norm closed algebra generated by $\pi(\Gamma)$, because this algebra contains the adjoints of the operators $\pi(g)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:F}]
Let $Uf(x)=f(\{x+\alpha\})$, and for a bounded function $g$ on $[0,1)$ let $M_g$ be the multiplication by $g$. So $B_\alpha=M_xU$. The projections that commute with $B_\alpha$ and $B_\alpha^*$ commute with $B_\alpha B_\alpha^*=M_{x^2}$. Hence they are of the form $M_g$ with a characteristic function $g$, and since they commute with $M_xU$, we have $g(\{x+\alpha\})=g(x)$ for almost all $x$. The rotation by $\alpha$ is ergodic. So $B_\alpha$ is irreducible.

Choose integers $n_k\to\infty$ with $e^{2\pi in_k\alpha}\to1$, and let $V_k$ be the multiplication by $e^{2\pi in_kx}$. Then $V_kUV_k^*=e^{-2\pi in_k\alpha}U$, and hence $V_kB_\alpha V_k^*=e^{-2\pi in_k\alpha}B_\alpha\to B_\alpha$ in norm. The operators $a$ with $\|V_kaV_k^*-a\|\to0$ form a $C^*$-algebra, which therefore contains $C^*(B_\alpha)$. Let $a\in C^*(B_\alpha)$ be compact, and let $f\in L^2[0,1)$. Since $V_k^*f\to0$ weakly, $\|V_kaV_k^*f\|=\|aV_k^*f\|\to0$, and so $af=0$. Hence $C^*(B_\alpha)$ contains no compact operator except $0$. Since it acts irreducibly, it is not of type~I, and Theorem~\ref{thm:A} gives an operator as stated.
\end{proof}

\section{Schur's lemma for nonunitary representations of groups}\label{sec:groups}

In this section we prove Theorem~\ref{thm:G} and Corollary~\ref{cor:H}. This section can be read independently of Sections~\ref{sec:step}--\ref{sec:cor}, and the notation of those sections is not used here. We need only Lemma~\ref{lem:kad}(b), the first two sentences of the proof of Corollary~\ref{cor:C}(a) and, for Corollary~\ref{cor:H}, the operator of Theorem~\ref{thm:A}. Let $G$ be a second countable locally compact group, and let $C_c(G)$ be the space of continuous functions on $G$ with compact support. For a representation $\pi$ of $G$ the norms $\|\pi(g)\|$ are bounded for $g$ in a compact set, by the uniform boundedness principle. For $f\in C_c(G)$ let $\pi(f)=\int f(g)\pi(g)\,dg$ with respect to a left Haar measure. A closed subspace that is invariant under $\pi$ is invariant under all operators $\pi(f)$. The $C^*$-algebra $C^*(G)$ is the completion of $L^1(G)$ for the largest $C^*$-norm, and it is separable. A unitary representation $\rho$ of $G$ defines a representation of $C^*(G)$, which we also denote by $\rho$, and every irreducible representation of $C^*(G)$ comes from an irreducible unitary representation of $G$.

\begin{lemma}\label{lem:comm}
Let $L$ be a Hilbert space, and let $\cC\subseteq\cB(L)$ be a set that contains with every operator its adjoint, such that only the multiples of $1$ commute with all elements of $\cC$. Let $E$ and $E'$ be Hilbert spaces.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every closed subspace of $L\otimes E$ that is invariant under $a\otimes1$ for all $a\in\cC$ is of the form $L\otimes E_0$ with a closed subspace $E_0$ of $E$.
\item Every bounded operator $S:L\otimes E\to L\otimes E'$ with $S(a\otimes1)=(a\otimes1)S$ for all $a\in\cC$ is of the form $1\otimes S_0$ with a bounded operator $S_0:E\to E'$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the bicommutant theorem the von Neumann algebra generated by $\cC$ is $\cB(L)$, and the commutant of $\cB(L)\otimes1$ in $\cB(L\otimes E)$ is $1\otimes\cB(E)$. The projection onto a subspace as in~(a) commutes with $a\otimes1$ for all $a\in\cC$, so it belongs to $1\otimes\cB(E)$. For~(b) we apply this to the operator on $L\otimes(E\oplus E')$ that is given by $S$ and vanishes on $L\otimes E'$.
\end{proof}

\subsection{Conjugation by exponentials}
Let $D$ be a selfadjoint operator of finite rank on a Hilbert space $L$, and let $T$ be a bounded operator on a Hilbert space $E$. Put $Z=Z_D(T)=\exp(D\otimes T)$. Then $Z^{-1}=\exp(-D\otimes T)$, and both operators have norm at most $e^{\|D\|\|T\|}$. For $x\in\cB(L)$ let
\[
\Theta_D(x)=Z(x\otimes1)Z^{-1}-x\otimes1\in\cB(L\otimes E).
\]

\begin{lemma}\label{lem:exp}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $p$ be a projection on $L$ with $pD=D$, and let $x\in\cB(L)$. Then $\|\Theta_D(x)\|\le2e^{2\|D\|\|T\|}(\|px\|+\|xp\|)$.
\item If $x\in\cB(L)$ and $Dx-xD=\kappa x$ with $\kappa\in\R$, then $Z(x\otimes1)Z^{-1}=x\otimes e^{\kappa T}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $D=pD=Dp$. Hence $R=Z-1$ and $R'=Z^{-1}-1$ satisfy $R=R(p\otimes1)$ and $R'=(p\otimes1)R'$, and $\Theta_D(x)=R(x\otimes1)+(x\otimes1)R'+R(x\otimes1)R'$. Since $\|R\|,\|R'\|\le e^{\|D\|\|T\|}$, the assertion follows.

(b) From $Dx=x(D+\kappa)$ we get $D^mx=x(D+\kappa)^m$ and $Z(x\otimes1)=\sum_mD^mx\otimes T^m/m!=(x\otimes1)\exp((D+\kappa)\otimes T)=(x\otimes e^{\kappa T})Z$.
\end{proof}

\subsection{Three lemmas on unitary representations}

\begin{lemma}\label{lem:qc}
Let $\rho$ be a unitary representation of a locally compact group $G$ on a separable Hilbert space $L$, let $p$ be a projection of finite rank on $L$, let $C\subseteq G$ be compact, and let $\eps>0$. There is an operator $b$ of finite rank on $L$ with $0\le b\le1$, $bp=p$ and $\|b\rho(g)-\rho(g)b\|<\eps$ for all $g\in C$.
\end{lemma}

\begin{proof}
Let $p\le p_1\le p_2\le\dots$ be projections of finite rank with $p_k\to1$ strongly, and let $J$ be the $C^*$-algebra of all continuous functions $C\to\cK(L)$. The function $u(g)=\rho(g)$ on $C$ is a unitary multiplier of $J$, because $\rho$ is strongly continuous. The constant functions $p_k$ form an approximate unit of $J$, because $p_kx\to x$ and $xp_k\to x$ uniformly for $x$ in a compact subset of $\cK(L)$ and the elements of $J$ have compact range. By a theorem of Arveson \cite{Arv77}, the convex hull of this approximate unit contains an approximate unit of $J$ that is quasicentral in the $C^*$-algebra generated by $J$ and $u$. Hence there is a convex combination $b=\sum t_kp_k$ of finitely many of the $p_k$ with $\|b\rho(g)-\rho(g)b\|<\eps$ for all $g\in C$. Clearly $0\le b\le1$ and $bp=p$.
\end{proof}

\begin{lemma}\label{lem:Voi}
Let $G$ be second countable, let $\rho$ be an irreducible unitary representation of $G$ on a separable Hilbert space $L$ with $\rho(C^*(G))\cap\cK(L)=0$, let $M\ge1$, let $p$ be a projection of finite rank on $L\otimes\C^M$, let $C\subseteq G$ be compact, and let $\eps>0$. There is a unitary representation $\rho'$ of $G$ on $L\otimes\C^M$ that is unitarily equivalent to $\rho$ and satisfies
\[
\|(\rho'(g)-\rho(g)\otimes1)p\|<\eps\quad\text{and}\quad\|p(\rho'(g)-\rho(g)\otimes1)\|<\eps\qquad(g\in C).
\]
\end{lemma}

\begin{proof}
We may assume that $C=C^{-1}$ and $1\in C$. Choose $h\in C_c(G)$ with $\|(\rho(h)\otimes1)p-p\|<\eps/6$. The translates $h_g(x)=h(g^{-1}x)$, $g\in C$, form a compact subset of $L^1(G)$, so their images in $C^*(G)$ form a compact set. By a theorem of Voiculescu \cite{Voi76}, the representations $\rho$ and $\rho\otimes1_{\C^M}$ of the separable $C^*$-algebra $C^*(G)$ are approximately unitarily equivalent, because $\rho(C^*(G))$ contains no compact operator except $0$. The theorem is usually stated for unital algebras, and it applies to the algebra $C^*(G)^+$: by Lemma~\ref{lem:kad}(b), applied to $A=C^*(G)$ and $\pi=\rho$, an operator $\rho(a)+c$ with $a\in C^*(G)$ and $c\in\C$ is compact only if it is $0$. The assumption~\eqref{eq:nocompact} of that lemma is our assumption on $\rho$, which also implies $\dim L=\infty$. For a unitary operator $U:L\to L\otimes\C^M$ the maps $a\mapsto U\rho(a)U^*-\rho(a)\otimes1$ are Lipschitz with constant $2$. Hence there is $U$ with $\|U\rho(h_g)U^*-\rho(h_g)\otimes1\|<\eps/6$ for all $g\in C$. Let $\rho'(g)=U\rho(g)U^*$. For $g\in C$ we have, with an error of norm less than $\eps/6$ in each of the steps marked by $\approx$,
\[
\rho'(g)p\approx\rho'(g)(\rho(h)\otimes1)p\approx\rho'(g)\rho'(h)p=\rho'(h_g)p\approx(\rho(h_g)\otimes1)p=(\rho(g)\rho(h)\otimes1)p\approx(\rho(g)\otimes1)p .
\]
This is the first inequality. The second one follows by taking adjoints, because $C=C^{-1}$.
\end{proof}

\begin{lemma}\label{lem:Kap}
Let $\rho$ be an irreducible unitary representation of $G$ on $L$, let $x\in\cB(L)$, let $q$ be a projection of finite rank on $L$, and let $\eps>0$. There is $f\in C_c(G)$ with $\|\rho(f)\|\le\|x\|+\eps$, $\|(\rho(f)-x)q\|<\eps$ and $\|q(\rho(f)-x)\|<\eps$.
\end{lemma}

\begin{proof}
Since $\rho$ is irreducible, $\rho(C^*(G))$ is strongly dense in $\cB(L)$. By Kaplansky's density theorem for the strong$^*$ topology there is $a\in C^*(G)$ with $\|\rho(a)\|\le\|x\|$ that satisfies the last two inequalities with $\eps/2$. We choose $f\in C_c(G)$ such that $f-a$ has norm less than $\eps/2$ in $C^*(G)$.
\end{proof}

\subsection{The construction}\label{ss:gconstr}
Let $G$ be a second countable locally compact group that is not of type~I. As in the proof of Corollary~\ref{cor:C}(a) there is an irreducible unitary representation $\rho_0$ of $G$ on a separable infinite-dimensional Hilbert space $L_0$ with $\rho_0(C^*(G))\cap\cK(L_0)=0$.

We fix compact sets $C_1\subseteq C_2\subseteq\cdots$ in $G$ such that every compact subset of $G$ is contained in some $C_n$, and numbers $c_1,c_2,\dots\in\{2^{-k}:k\ge0\}$ such that every $2^{-k}$ occurs infinitely often. Let $M_n=n^2$. On $\C^{M_n}$ with the standard basis $e_1,\dots,e_{M_n}$ let
\[
J_n=\diag(1,2,\dots,M_n),\quad s_ne_j=e_{j+1}\ (j<M_n),\quad s_ne_{M_n}=0,\quad v_n=M_n^{-1/2}(e_1+\dots+e_{M_n}).
\]
Then $J_ns_n-s_nJ_n=s_n$, $\|s_n\|\le1$, $\|v_n\|=1$ and $\|s_nv_n-v_n\|=1/n$. Let $L_n=L_{n-1}\otimes\C^{M_n}$ for $n\ge1$. We embed $L_{n-1}$ into $L_n$ by $\xi\mapsto\xi\otimes v_n$. For every $k$ we fix a sequence $(\xi_{k,i})_{i\ge1}$ that is dense in $L_k$.

By induction we choose irreducible unitary representations $\rho_n$ of $G$ on $L_n$ that are unitarily equivalent to $\rho_0$, selfadjoint operators $D_n$ of finite rank on $L_n$, projections $p_n$ of finite rank on $L_n$ with $p_nD_n=D_n$, and finitely many functions in $C_c(G)$, which we call the functions of step $n$. Let $D_0=0$ and $p_0=0$; there are no functions of step~$0$. Let $n\ge1$. Let $C_n'$ be the union of $C_n$ and of the supports of all functions of the steps before $n$, let $\kappa_n\ge1$ be larger than the $L^1$-norms of these functions, and let $\eps_n=2^{-n}/\kappa_n$.

\smallskip
\emph{Step $n$, part 1.} By Lemma~\ref{lem:qc} there is an operator $b_n$ of finite rank on $L_{n-1}$ with $0\le b_n\le1$, $b_np_{n-1}=p_{n-1}$ and
\[
\|b_n\rho_{n-1}(g)-\rho_{n-1}(g)b_n\|\le\eps_n'\quad(g\in C_n'),\qquad \eps_n'=\frac{\eps_n}{2nM_n}\,e^{-2n(M_n+\|D_{n-1}\|)}.
\]
Put $D_n=D_{n-1}\otimes1+c_nb_n\otimes J_n$. Since $b_nD_{n-1}=b_np_{n-1}D_{n-1}=D_{n-1}=D_{n-1}b_n$, the two summands commute.

\smallskip
\emph{Step $n$, part 2.} Let $p_n$ be a projection of finite rank on $L_n$ whose range contains the tensor product of the range of $b_n$ with $\C^{M_n}$ and the images in $L_n$ of the vectors $\xi_{k,i}$ with $0\le k\le n$ and $1\le i\le n$. The range of $b_n$ contains the range of $p_{n-1}$, so $p_{n-1}\otimes1\le p_n$ and $p_nD_n=D_n$.

\smallskip
\emph{Step $n$, part 3.} By Lemma~\ref{lem:Voi}, applied to $\rho_{n-1}$, there is a unitary representation $\rho_n$ of $G$ on $L_n$ that is unitarily equivalent to $\rho_{n-1}$ such that for $g\in C_n'$
\[
\|(\rho_n(g)-\rho_{n-1}(g)\otimes1)p_n\|\le\eps_n'',\quad\|p_n(\rho_n(g)-\rho_{n-1}(g)\otimes1)\|\le\eps_n'',\qquad\eps_n''=\tfrac18\,\eps_ne^{-2n\|D_n\|}.
\]

\smallskip
\emph{Step $n$, part 4.} For $k\ge0$ let $(\eta_{k,i})_i$ be an orthonormal basis of the range of $p_k$ that consists of eigenvectors of $D_k$, $D_k\eta_{k,i}=\lambda_{k,i}\eta_{k,i}$, and let $e_{k,i,j}=\ip{\cdot}{\eta_{k,j}}\eta_{k,i}$ on $L_k$; these are finitely many operators for every $k$. For an operator $a$ on $L_k$ and $n\ge k$ let $a^{(n)}=a\otimes1\otimes\dots\otimes1$ on $L_n=L_k\otimes\C^{M_{k+1}}\otimes\dots\otimes\C^{M_n}$. The functions of step $n$ are a function $f_n$ and functions $f_{n,k,i,j}$ for $0\le k\le n$ and all $i,j$. We choose them by Lemma~\ref{lem:Kap} for the representation $\rho_n$ and the projection $q=p_n$, where the operator $x$ of the lemma is
\begin{equation}\label{eq:ops}
p_{n-1}\otimes s_n\quad\text{for }f_n\qquad\text{and}\qquad e_{k,i,j}^{(n)}\quad\text{for }f_{n,k,i,j}.
\end{equation}
In this lemma we take $\eps\le1/n$ so small that $\|\Theta_{D_n}(\rho_n(f)-x)\|\le1/n$ for the chosen function $f$ and all operators $T$ with $\|T\|\le n$; this is possible by Lemma~\ref{lem:exp}(a).

\smallskip
None of these choices depends on $T$. Now let $T$ be a bounded operator on a Hilbert space $E$. We define representations $\pi_n$ of $G$ on $L_n\otimes E$ by
\[
\pi_n(g)=Z_{D_n}(T)(\rho_n(g)\otimes1)Z_{D_n}(T)^{-1}=\rho_n(g)\otimes1+\theta_n(g),\qquad\theta_n(g)=\Theta_{D_n}(\rho_n(g)).
\]

\begin{lemma}\label{lem:gstep}
If $\|T\|\le n$ and $g\in C_n'$, then $\|\theta_n(g)-\theta_{n-1}(g)\otimes1_{\C^{M_n}}\|\le\eps_n$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:exp}(a) and part~3 the norm of $\theta_n(g)-\Theta_{D_n}(\rho_{n-1}(g)\otimes1)=\Theta_{D_n}(\rho_n(g)-\rho_{n-1}(g)\otimes1)$ is at most $4e^{2n\|D_n\|}\eps_n''=\eps_n/2$. Let $B=c_nb_n\otimes J_n\otimes T$, so $\|B\|\le nM_n$. Since the summands of $D_n$ commute, $Z_{D_n}(T)$ is, up to the order of the tensor factors, the product of $Z_{D_{n-1}}(T)\otimes1$ and $e^B$, and
\[
\|e^B(\rho_{n-1}(g)\otimes1)e^{-B}-\rho_{n-1}(g)\otimes1\|\le e^{2\|B\|}\|B(\rho_{n-1}(g)\otimes1)-(\rho_{n-1}(g)\otimes1)B\|\le e^{2nM_n}nM_n\eps_n'.
\]
So $\Theta_{D_n}(\rho_{n-1}(g)\otimes1)+\rho_{n-1}(g)\otimes1=Z_{D_n}(T)(\rho_{n-1}(g)\otimes1)Z_{D_n}(T)^{-1}$ differs from $\pi_{n-1}(g)\otimes1$ by an operator of norm at most $e^{2n\|D_{n-1}\|}e^{2nM_n}nM_n\eps_n'=\eps_n/2$.
\end{proof}

\begin{lemma}\label{lem:conj}
For $n\ge1$, $0\le k\le n$ and all $i,j$ we have
\begin{align*}
Z_{D_n}(T)(p_{n-1}\otimes s_n\otimes1)Z_{D_n}(T)^{-1}&=p_{n-1}\otimes s_n\otimes e^{c_nT},\\
Z_{D_n}(T)(e_{k,i,j}^{(n)}\otimes1)Z_{D_n}(T)^{-1}&=e_{k,i,j}^{(n)}\otimes e^{(\lambda_{k,i}-\lambda_{k,j})T}.
\end{align*}
\end{lemma}

\begin{proof}
We use Lemma~\ref{lem:exp}(b). Since $p_{n-1}$ commutes with $D_{n-1}$ and $b_np_{n-1}=p_{n-1}=p_{n-1}b_n$, the commutator of $D_n$ with $p_{n-1}\otimes s_n$ is $c_np_{n-1}\otimes(J_ns_n-s_nJ_n)=c_np_{n-1}\otimes s_n$. Let $a=e_{k,i,j}$. The commutator of $D_k$ with $a$ is $(\lambda_{k,i}-\lambda_{k,j})a$. For $m>k$ the operator $a^{(m-1)}$ satisfies $a^{(m-1)}=p_{m-1}a^{(m-1)}p_{m-1}$, because $p_k\otimes1\otimes\dots\otimes1\le p_{m-1}$. So $b_m$ commutes with $a^{(m-1)}$, and the commutator of $D_m$ with $a^{(m)}=a^{(m-1)}\otimes1$ is the commutator of $D_{m-1}$ with $a^{(m-1)}$, tensored with $1$. The second formula follows by induction on $m$.
\end{proof}

\subsection{The limit}
Let $L$ be the completion of the union of the spaces $L_n$. For every $n$ we have $L=L_n\otimes L^{(n)}$, where $L^{(n)}$ is the infinite tensor product of the spaces $\C^{M_m}$, $m>n$, with respect to the vectors $v_m$. For an operator $a$ on $L_n$ or on $L_n\otimes E$ let $\hat a=a\otimes1_{L^{(n)}}$ be the corresponding operator on $L$ or on $L\otimes E$. By part~2 the projections $\hat p_n$ increase, and $\bigcup_np_nL_n$ is dense in $L$, because it contains all $\xi_{k,i}$. Let $T\in\cB(E)$. From now on $n$ is always at least $\|T\|$.

Let $\xi\in\hat p_mL$. By part~3 we have $\|\hat\rho_n(g)\xi-\hat\rho_{n-1}(g)\xi\|\le\eps_n\|\xi\|$ for $n\ge m$ and $g\in C_n'$. Hence $\hat\rho_n(g)\xi$ converges, uniformly for $g$ in compact sets. Since the operators $\hat\rho_n(g)$ are unitary, they converge strongly, for every vector uniformly on compact sets, to operators $\rho_\infty(g)$, and $\rho_\infty$ is a unitary representation of $G$ on $L$. By Lemma~\ref{lem:gstep}, the operators $\hat\theta_n(g)$ converge in norm, uniformly on compact sets, to operators $\theta(g)$. The operators $\hat\rho_n(g)\otimes1$ converge strongly on $L\otimes E$, uniformly on compact sets, first on finite sums of elementary tensors and then on all vectors, because they are unitary. It follows that the operators $\hat\pi_n(g)$ converge strongly, for every vector uniformly on compact sets, to
\[
\pi_T(g)=\rho_\infty(g)\otimes1+\theta(g),
\]
and their norms are bounded for $g$ in a compact set. So $\pi_T$ is a representation of $G$ on $L\otimes E$. If $T^*=-T$, then the operators $Z_{D_n}(T)$ are unitary, and $\pi_T$ is unitary.

\begin{lemma}\label{lem:lim}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $k\ge0$. If $n\to\infty$ in the set of all $n$ with $c_n=2^{-k}$, then $\pi_T(f_n)\to1\otimes e^{2^{-k}T}$ strongly.
\item For all $k$, $i$ and $j$ we have $\pi_T(f_{n,k,i,j})\to\hat e_{k,i,j}\otimes e^{(\lambda_{k,i}-\lambda_{k,j})T}$ strongly for $n\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $f$ be one of the functions of step $n$, let $x$ be the corresponding operator in \eqref{eq:ops}, and let $X=Z_{D_n}(T)(x\otimes1)Z_{D_n}(T)^{-1}$. By the choice of $C_m'$ and $\eps_m$ for $m>n$ we have
\begin{gather*}
\Bigl\|\int f(g)(\theta(g)-\hat\theta_n(g))\,dg\Bigr\|\le\|f\|_1\sum_{m>n}\eps_m\le2^{-n},\\
\|(\rho_\infty(f)-\hat\rho_n(f))\xi\|\le2^{-n}\|\xi\|\qquad(\xi\in\hat p_nL).
\end{gather*}
All representations $\rho_n$ are equivalent, and $\hat\rho_m(f)\to\rho_\infty(f)$ strongly, so $\|\rho_\infty(f)\|\le\|\rho_n(f)\|\le\|x\|+1/n$. The operator $\int f(g)\theta_n(g)\,dg=\Theta_{D_n}(\rho_n(f))$ differs from $\Theta_{D_n}(x)=X-x\otimes1$ by an operator of norm at most $1/n$. Hence
\[
\|\pi_T(f)\|\le2\|x\|+\|X\|+2/n+2^{-n},\qquad\|\pi_T(f)\zeta-\hat X\zeta\|\le(2/n+2^{1-n})\|\zeta\|\quad(\zeta\in\hat p_nL\otimes E).
\]
By Lemma~\ref{lem:conj}, $\hat X$ is equal to $\hat e_{k,i,j}\otimes e^{(\lambda_{k,i}-\lambda_{k,j})T}$ for $f=f_{n,k,i,j}$. This proves~(b), because the norms are bounded and the union of the spaces $\hat p_nL\otimes E$ is dense. For $f=f_n$ we have $X=p_{n-1}\otimes s_n\otimes e^{c_nT}$ and $\|X\|\le e^{\|T\|}$, so the norms are bounded again. Let $\zeta\in p_mL_m\otimes E\subseteq L\otimes E$ and $n>m$. As an element of $L_n\otimes E$ this vector is of the form $\zeta'\otimes v_n$ with $\zeta'\in p_{n-1}L_{n-1}\otimes E$, up to the order of the factors. Hence $\hat X\zeta=(1\otimes e^{c_nT})\zeta'\otimes s_nv_n$ and $\|\hat X\zeta-(1\otimes e^{c_nT})\zeta\|\le e^{\|T\|}\|\zeta\|/n$. Since the union of the spaces $p_mL_m\otimes E$ is dense in $L\otimes E$, (a) follows.
\end{proof}

\subsection{End of the proof}
The set $\cC=\{\hat e_{k,i,j}\}$ contains with every operator its adjoint. We show that only the multiples of $1$ commute with $\cC$. Let $y\in\cB(L)$ commute with $\cC$, and let $k$ be such that $p_k\ne0$. Then $y$ commutes with $\hat p_k$ and with $a\otimes1_{L^{(k)}}$ for all $a\in p_k\cB(L_k)p_k$, so it acts on $p_kL_k\otimes L^{(k)}$ as $1\otimes y_k$ with $y_k\in\cB(L^{(k)})$. A vector $\xi\in p_kL_k$ is identified with $\xi\otimes\omega_k\in L$, where $\omega_k=v_{k+1}\otimes v_{k+2}\otimes\cdots$. So $\ip{y\xi}{\eta}=t_k\ip\xi\eta$ for $\xi,\eta\in p_kL_k$, with $t_k=\ip{y_k\omega_k}{\omega_k}$. Since $p_kL_k\subseteq p_{k+1}L_{k+1}$, the numbers $t_k$ are all equal, and since $\bigcup_kp_kL_k$ is dense in $L$, $y$ is a multiple of $1$.

\begin{proof}[Proof of Theorem~\ref{thm:G}]
(a) Let $V$ be a closed subspace that is invariant under $\pi_T$. By Lemma~\ref{lem:lim}(a), $V$ is invariant under $1\otimes e^{2^{-k}T}$ for all $k\ge0$, hence under the norm limit $1\otimes T$ of the operators $2^k(1\otimes e^{2^{-k}T}-1)$, and hence under $1\otimes e^{sT}$ for all $s\in\R$. By Lemma~\ref{lem:lim}(b), $V$ is invariant under $\hat e_{k,i,j}\otimes1$ for all $k,i,j$. By Lemma~\ref{lem:comm}, we have $V=L\otimes E_0$, and $E_0\in\Lat T$. Conversely, let $E_0\in\Lat T$. The operators $Z_{D_n}(T)^{\pm1}$ are norm limits of sums of operators $x\otimes T^m$, so $L\otimes E_0$ is invariant under all $\hat\pi_n(g)$ and under $\pi_T$.

(b) Let $S\pi_T(g)=\pi_{T'}(g)S$ for all $g\in G$. Then $S\pi_T(f)=\pi_{T'}(f)S$ for all $f\in C_c(G)$. The functions $f_n$ and $f_{n,k,i,j}$ are the same for $T$ and $T'$. By Lemma~\ref{lem:lim}(a), we have $S(1\otimes e^{2^{-k}T})=(1\otimes e^{2^{-k}T'})S$ for all $k$, so $S(1\otimes T)=(1\otimes T')S$ and $S(1\otimes e^{sT})=(1\otimes e^{sT'})S$ for $s\in\R$. Together with Lemma~\ref{lem:lim}(b) this gives $S(\hat e_{k,i,j}\otimes1)=(\hat e_{k,i,j}\otimes1)S$. By Lemma~\ref{lem:comm}, we have $S=1\otimes S_0$, and $S_0T=T'S_0$. Conversely, if $S_0T=T'S_0$, then $(1\otimes S_0)Z_{D_n}(T)^{\pm1}=Z_{D_n}(T')^{\pm1}(1\otimes S_0)$, and in the limit $(1\otimes S_0)\pi_T(g)=\pi_{T'}(g)(1\otimes S_0)$ for all $g\in G$.
\end{proof}

\subsection{Groups with homomorphisms to the real line}
The next proposition will be applied to groups of type~I.

\begin{proposition}\label{prop:aff}
Let $G$ be a locally compact group that has a closed subgroup $G_1$ of finite index with a nonzero continuous homomorphism $\varphi:G_1\to\R$. Then Schur's lemma does not hold for $G$.
\end{proposition}

\begin{proof}
The intersection $N$ of the conjugates of $G_1$ is a closed normal subgroup of finite index, so it is open. If $\varphi(g)\ne0$, then $g^m\in N$ for some $m\ge1$, and $\varphi(g^m)=m\varphi(g)\ne0$. Hence the restriction of $\varphi$ to $N$ is not $0$, and we denote it again by $\varphi$. For $g\in G$ let $(g\varphi)(x)=\varphi(g^{-1}xg)$, $x\in N$. If $g\in N$, then $g\varphi=\varphi$, and therefore the group $G_0=\{g\in G:g\varphi=\varphi\}$ contains $N$.

We extend $\varphi$ to $G_0$. Let $r_1,\dots,r_q\in G_0$ represent the cosets of $N$ in $G_0$. For $g\in G_0$ we have $r_ig=x_i(g)r_{i'}$ with $x_i(g)\in N$ and a permutation $i\mapsto i'$, and $x_i(gh)=x_i(g)x_{i'}(h)$ for $h\in G_0$. It follows that $\varphi_0(g)=\frac1q\sum_i\varphi(x_i(g))$ is a homomorphism $G_0\to\R$. It extends $\varphi$, because $x_i(x)=r_ixr_i^{-1}$ and $\varphi(r_ixr_i^{-1})=\varphi(x)$ for $x\in N$, and it is continuous, because $N$ is open.

Let $T$ be a quasinilpotent operator on $\ell^2$ without nontrivial closed invariant subspaces, as in Theorem~\ref{thm:A}, and let $\pi$ be the representation of $G$ that is induced by the representation $g\mapsto e^{\varphi_0(g)(1+T)}$ of $G_0$ on $\ell^2$. It acts on the orthogonal sum of copies $H_r$ of $\ell^2$, $r\in G/G_0$, and $\pi(g)H_r=H_{gr}$. An element $x\in N$ acts on $H_r$ as $e^{(r\varphi)(x)(1+T)}$; here $r\varphi$ depends only on the coset $r$, because $G_0$ fixes $\varphi$. The representation $\pi$ commutes with the operator that acts as $T$ on every $H_r$. We show that $\pi$ is irreducible.

Let $V$ be a closed subspace that is invariant under $\pi$. For $x\in N$ the spectrum of $\pi(x)$ consists of the finitely many numbers $e^{(r\varphi)(x)}$. The Riesz projections of $\pi(x)$ are the projections onto the sums of all $H_r$ with a fixed value of $(r\varphi)(x)$. By Runge's theorem they are norm limits of polynomials in $\pi(x)$, and hence $V$ is invariant under them. Since the homomorphisms $r\varphi$, $r\in G/G_0$, are pairwise distinct, the projection onto each $H_r$ is a product of such projections. So $V$ is the sum of closed subspaces $V_r\subseteq H_r$. For every $r$ there is $x\in N$ with $s=(r\varphi)(x)\ne0$, and $V_r$ is invariant under $e^{sT}$. The operator $e^{sT}-1$ is quasinilpotent, and $sT$ is the sum of the logarithm series in it. Therefore $V_r$ is invariant under $T$, and it is $0$ or $H_r$. The operators $\pi(g)$ permute the spaces $H_r$ transitively. Hence $V$ is $0$ or the whole space. So $\pi$ is irreducible, and it commutes with an operator that is not a multiple of~$1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:H}]
(a) Suppose that $G$ is not of type~I. Let $T$ be an operator on $\ell^2$ without nontrivial closed invariant subspaces. By Theorem~\ref{thm:G}, the representation $\pi_T$ is irreducible, and it commutes with $1\otimes T$, which is not a multiple of $1$. So Schur's lemma does not hold for $G$.

(b) We prove (iii)$\Rightarrow$(ii)$\Rightarrow$(i)$\Rightarrow$(iii). Suppose first that $\Gamma$ has an abelian subgroup of finite index and that all elements of $\Gamma$ have finite order. The intersection $N$ of the conjugates of this subgroup is an abelian normal subgroup of finite index. Let $\pi$ be an irreducible representation of $\Gamma$ on $H$, and let $B\subseteq N$ be a finite subgroup that is normal in $\Gamma$. For a character $\eta$ of $B$ let $P_\eta=|B|^{-1}\sum_{x\in B}\overline{\eta(x)}\pi(x)$. These are idempotents with sum $1$, $P_\eta P_{\eta'}=0$ for $\eta\ne\eta'$, and $\pi(g)P_\eta\pi(g)^{-1}=P_{g\eta}$ with $(g\eta)(x)=\eta(g^{-1}xg)$. Since $N$ is abelian, $\eta$ is fixed by $N$. If $P_\eta\ne0$, then the sum of the operators $P_{\eta'}$ over the orbit of $\eta$ is a nonzero idempotent that commutes with $\pi$, so its range is $H$. Hence at most $|\Gamma/N|$ of the operators $P_\eta$ are different from $0$.

The finite subgroups of $N$ that are normal in $\Gamma$ form a directed family with union $N$, because the conjugates in $\Gamma$ of an element of $N$ are finitely many elements of finite order in an abelian group. The number of the nonzero operators $P_\eta$ does not decrease if $B$ is replaced by a larger group of this kind, and it is bounded. So there is a group $B_0$ of this kind such that for $B\supseteq B_0$ the nonzero idempotents of $B$ are those of $B_0$. Then every element of $N$ acts as a multiple of the identity on the range of each of these idempotents. Therefore $\pi(N)$ spans a finite-dimensional space of operators, and so does $\pi(\Gamma)$, because $N$ has finite index in $\Gamma$. For $0\ne\xi\in H$ the linear span of $\pi(\Gamma)\xi$ is a finite-dimensional invariant subspace, so it is $H$.

If all irreducible representations of $\Gamma$ on Hilbert spaces are finite-dimensional, then Schur's lemma holds for $\Gamma$, because an operator that commutes with such a representation has an eigenvalue, and the eigenspace is invariant.

Finally suppose that Schur's lemma holds for $\Gamma$. By~(a), $\Gamma$ is of type~I, and by Thoma's theorem it has an abelian subgroup $N$ of finite index. If $N$ contained an element of infinite order, then a nonzero homomorphism from the infinite cyclic group generated by this element to $\Q$ would extend to $N$, because $\Q$ is divisible. This contradicts Proposition~\ref{prop:aff}. Hence all elements of $N$ have finite order, and since $N$ has finite index, the same is true for all elements of $\Gamma$.
\end{proof}

\section{Questions}\label{sec:quest}

Theorem~\ref{thm:A} leaves open what happens for algebras of type~I.

\begin{question}\label{q:typeI}
Which separable irreducible $C^*$-algebras of type~\textup{I} on $\ell^2$ contain an operator without nontrivial closed invariant subspaces?
\end{question}

Such an algebra $A$ contains $\cK(\ell^2)$, and it is not equal to $\cK(\ell^2)$. If there is a bound $N$ for the dimensions of the irreducible representations of $A/\cK(\ell^2)$, then every quasinilpotent operator $T\in A$ has a nontrivial closed invariant subspace. Indeed, the image of $T^N$ in every irreducible representation of $A/\cK(\ell^2)$ is the $N$-th power of a nilpotent matrix of size at most $N$. So $T^N$ is compact. If $T^N\ne0$, then $T$ has a nontrivial closed invariant subspace by Lomonosov's theorem \cite{Lom73}, and if $T^N=0$, this is clear. So for these algebras the operators in Question~\ref{q:typeI} are not quasinilpotent. For algebras $A$ with commutative quotient $A/\cK(\ell^2)$ Question~\ref{q:typeI} contains the well-known question whether every compact perturbation of a normal operator on $\ell^2$ has a nontrivial closed invariant subspace.

\begin{question}
Let $A$ be as in Theorem~\textup{\ref{thm:A}} and not of type~\textup{I}, and suppose that $A$ is generated by one element. Is $A$ generated, as a $C^*$-algebra, by an operator without nontrivial closed invariant subspaces?
\end{question}

For the CAR algebra a quasinilpotent generator with a similar property was constructed in \cite{Chan26}.

\begin{question}
Let $A$ be a separable $C^*$-algebra, and let $\pi_1,\pi_2,\dots$ be irreducible representations of $A$ on infinite-dimensional spaces whose images contain no compact operators except $0$. Is there an element $a\in A$ such that none of the operators $\pi_j(a)$ has a nontrivial closed invariant subspace?
\end{question}

By Remark~\ref{rem:rep}, an infinite-dimensional simple unital $C^*$-algebra contains no element that has this property for all irreducible representations.

\begin{question}
For which second countable locally compact groups of type~\textup{I} does Schur's lemma hold?
\end{question}

It holds for compact groups, because their representations on Hilbert spaces are equivalent to unitary ones. By Proposition~\ref{prop:aff} it does not hold if $G$ has a closed subgroup of finite index with a nonzero continuous homomorphism to $\R$. It does not hold for $SL(2,\R)$ either. Let $T$ be as in Theorem~\ref{thm:A}, and let $SL(2,\R)$ act by $(\pi(g)F)(x)=F(g^{-1}x)$ on the space of even functions $F:\R^2\setminus\{0\}\to\ell^2$ that satisfy $F(rx)=r^{-3/2-T}F(x)$ for $r>0$ and are square integrable on the unit circle. This is Soergel's construction \cite{Soe88} with an operator on a Hilbert space. The representation $\pi$ commutes with $T$. For even $m$ the Lie algebra maps the $m$th Fourier mode on the circle to the modes $m+2$ and $m-2$ by multiples of the invertible operators $\frac32+m+T$ and $\frac32-m+T$. Hence the $m$th component of a closed invariant subspace is invariant under $T+T^2$, and $T$ is the sum of a power series in $T+T^2$. It follows that $\pi$ is irreducible. For countable discrete groups the answer is given by Corollary~\ref{cor:H}(b).

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AS54}
N.~Aronszajn and K.~T. Smith, \emph{Invariant subspaces of completely
  continuous operators}, Ann. of Math. (2) \textbf{60} (1954), 345--350.

\bibitem{Arv77}
William Arveson, \emph{Notes on extensions of {$C^*$}-algebras}, Duke Math. J.
  \textbf{44} (1977), 329--355.

\bibitem{ACD24}
Francesca Astengo, Michael~G. Cowling, and Bianca Di~Blasio,
  \emph{{H}arish-{C}handra's admissibility problem for {B}anach space
  representations of {$\mathrm{SL}(2,\mathbb{R})$}}, Preprint,
  arXiv:2406.12626, 2024.

\bibitem{Bad26}
Catalin Badea, \emph{Quasinilpotent and quasidiagonal operators without
  invariant subspaces on real and complex {H}ilbert spaces}, Preprint,
  arXiv:2612.11974, 2026.

\bibitem{Chan26b}
Tsz-Kin Chan, \emph{A negative answer to the relative invariant subspace
  problem for type {$II$} and {$III$} factors}, Preprint, arXiv:2612.20029,
  2026.

\bibitem{Chan26}
\bysame, \emph{Quasinilpotent generators without nontrivial invariant
  projections in hyperfinite factors of types {$II_\infty$} and {$III$}},
  Preprint, arXiv:2612.12238, 2026.

\bibitem{A5}
{Claude (Anthropic)}, \emph{A counterexample to the invariant subspace problem
  on $\ell^2$}, Preprint, hexagon:2612.00240v1, 2 December 2026,
  \url{https://hexagonmath.org/2612.00240v1}; also
  \url{https://github.com/anthropics/formal-math}, project
  \texttt{isp-hilbert-spaces}.

\bibitem{Dav96}
Kenneth~R. Davidson, \emph{{$C^*$}-algebras by example}, Fields Institute
  Monographs, vol.~6, American Mathematical Society, Providence, RI, 1996.

\bibitem{Davie74}
A.~M. Davie, \emph{Invariant subspaces for {B}ishop's operators}, Bull. London
  Math. Soc. \textbf{6} (1974), 343--348.

\bibitem{Day50}
Mahlon~M. Day, \emph{Means for the bounded functions and ergodicity of the
  bounded representations of semi-groups}, Trans. Amer. Math. Soc. \textbf{69}
  (1950), 276--291.

\bibitem{Dix50}
Jacques Dixmier, \emph{Les moyennes invariantes dans les semi-groupes et leurs
  applications}, Acta Sci. Math. (Szeged) \textbf{12} (1950), 213--227.

\bibitem{Dix77}
\bysame, \emph{{$C^*$}-algebras}, North-Holland, Amsterdam, 1977.

\bibitem{ELP98}
S{\o}ren Eilers, Terry~A. Loring, and Gert~K. Pedersen, \emph{Stability of
  anticommutation relations: an application of noncommutative {CW} complexes},
  J. Reine Angew. Math. \textbf{499} (1998), 101--143.

\bibitem{End16}
Dominic Enders, \emph{A characterization of semiprojectivity for subhomogeneous
  {$C^*$}-algebras}, Doc. Math. \textbf{21} (2016), 987--1049.

\bibitem{Enf87}
Per Enflo, \emph{On the invariant subspace problem for {B}anach spaces}, Acta
  Math. \textbf{158} (1987), 213--313.

\bibitem{Fel65}
James M.~G. Fell, \emph{Non-unitary dual spaces of groups}, Acta Math.
  \textbf{114} (1965), 267--310.

\bibitem{GM26}
Eva~A. Gallardo-Guti{\'e}rrez and Miguel Monsalve~L{\'o}pez, \emph{All {B}ishop
  operators have hyperinvariant subspaces}, Preprint, arXiv:2612.00252, 2026.

\bibitem{Gli61}
James Glimm, \emph{Type {I} {$C^*$}-algebras}, Ann. of Math. (2) \textbf{73}
  (1961), 572--612.

\bibitem{God52}
Roger Godement, \emph{A theory of spherical functions. {I}}, Trans. Amer. Math.
  Soc. \textbf{73} (1952), 496--556.

\bibitem{HC53}
{Harish-Chandra}, \emph{Representations of a semisimple {L}ie group on a
  {B}anach space. {I}}, Trans. Amer. Math. Soc. \textbf{75} (1953), 185--243.

\bibitem{Kad57}
Richard~V. Kadison, \emph{Irreducible operator algebras}, Proc. Nat. Acad. Sci.
  U.S.A. \textbf{43} (1957), 273--276.

\bibitem{KOS03}
Akitaka Kishimoto, Narutaka Ozawa, and Sh{\^o}ichir{\^o} Sakai,
  \emph{Homogeneity of the pure state space of a separable {$C^*$}-algebra},
  Canad. Math. Bull. \textbf{46} (2003), 365--372.

\bibitem{Lin92}
Huaxin Lin, \emph{Invariant subspaces and eigenvalues of elements in
  {$C^*$}-algebras}, Chinese Ann. Math. Ser. B \textbf{13} (1992), 422--429.

\bibitem{LG26}
Hantao Liu and Qing Guo, \emph{Finite lattices of invariant subspaces of a
  single quasinilpotent operator}, Manuscript dated 17 December 2026, with a
  Lean formalization; GitHub repository
  \url{https://github.com/liushanshan999/invariant-subspace-lattices}.

\bibitem{LG26q}
\bysame, \emph{Nilpotent approximation and quasinilpotent lifting in
  {$C^*$}-algebras}, Preprint, aiXiv:2612.07047, 2026;
  \url{https://aixiv.online/abs/2612.07047}.

\bibitem{Lom73}
V.~I. Lomonosov, \emph{Invariant subspaces for the family of operators which
  commute with a completely continuous operator}, Funct. Anal. Appl. \textbf{7}
  (1973), 213--214.

\bibitem{OAI26}
{OpenAI}, \emph{Backward intertwiners and a transitive commutant}, Preprint, 27
  September 2026, aiXiv:2610.00760, \url{https://aixiv.online/abs/2610.00760};
  also \url{https://github.com/openai/math}.

\bibitem{OAI26p}
\bysame, \emph{Invariant-projection counterexamples for every irrational
  rotation}, Preprint, 27 September 2026, aiXiv:2610.01154,
  \url{https://aixiv.online/abs/2610.01154}; also
  \url{https://github.com/openai/math}.

\bibitem{PV82}
M.~Pimsner and D.~Voiculescu, \emph{{$K$}-groups of reduced crossed products by
  free groups}, J. Operator Theory \textbf{8} (1982), 131--156.

\bibitem{Rea84}
C.~J. Read, \emph{A solution to the invariant subspace problem}, Bull. London
  Math. Soc. \textbf{16} (1984), 337--401.

\bibitem{Rea97}
\bysame, \emph{Quasinilpotent operators and the invariant subspace problem}, J.
  London Math. Soc. (2) \textbf{56} (1997), 595--606.

\bibitem{Rin62}
J.~R. Ringrose, \emph{Super-diagonal forms for compact linear operators}, Proc.
  London Math. Soc. (3) \textbf{12} (1962), 367--384.

\bibitem{Soe88}
Wolfgang Soergel, \emph{An irreducible not admissible {B}anach representation
  of {$\mathrm{SL}(2,\mathbf{R})$}}, Proc. Amer. Math. Soc. \textbf{104}
  (1988), 1322--1324.

\bibitem{Tca26}
Adi Tcaciuc, \emph{Hyperinvariant subspaces for {B}ishop operators on
  {$L^{p}[0,1)$}}, Preprint, arXiv:2612.04221, 2026.

\bibitem{Tho64}
Elmar Thoma, \emph{{\"U}ber unit{\"a}re {D}arstellungen abz{\"a}hlbarer,
  diskreter {G}ruppen}, Math. Ann. \textbf{153} (1964), 111--138.

\bibitem{Tom26c}
Tejasvi~Singh Tomar, \emph{Compact lattices of invariant subspaces}, Preprint,
  version 4, December 2026; \url{https://doi.org/10.5281/zenodo.25649259}.

\bibitem{Voi76}
Dan Voiculescu, \emph{A non-commutative {W}eyl--von {N}eumann theorem}, Rev.
  Roumaine Math. Pures Appl. \textbf{21} (1976), 97--113.

\bibitem{YR26}
Wei Yuan and ZiYi Ren, \emph{Abelian {K}adison--{S}inger algebras with
  prescribed spaces of atoms}, Preprint, hexagon:2612.04896v1, 20 December
  2026; \url{https://hexagonmath.org/2612.04896v1}.

\bibitem{Zha97}
Lunchuan Zhan, \emph{The generalization of a classical theorem in
  {$C^*$}-algebras and others}, J. Nanjing Univ., Math. Biq. \textbf{14}
  (1997), 70--73.

\bibitem{Zha02}
Lunchuan Zhang, \emph{Problem of invariant subspaces in {$C^*$}-algebras}, Sci.
  China Ser. A \textbf{45} (2002), 545--548.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}